\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.2in,textheight=8.9in,
  hcentering,top=1.05in,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,booktabs,array,tabularx}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage{lmodern}
\AtBeginDocument{}
\usepackage[hidelinks,unicode]{hyperref}

\hypersetup{
  pdftitle={Unbounded-Collusion Secret-Key Single-Decryptor Encryption from Plain Decision-LWE without Obfuscation},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Quantum cryptography, single-decryptor encryption, plain Decision-LWE, unbounded collusion, zero obfuscation}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\up}{\operatorname{up}}
\newcommand{\negl}{\operatorname{negl}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\ek}{\mathsf{ek}}
\newcommand{\msk}{\mathsf{msk}}

\title{\vspace{-1.8em}\large\bfseries Unbounded-Collusion Secret-Key Single-Decryptor Encryption\\[3pt]
from Plain Decision-LWE without Obfuscation}
\author{Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}} \and Peiwei Wu}
\date{2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
In the LWE construction of single-decryptor encryption (SDE) by \c{C}akan et~al.\ (CRYPTO~2026), the largest coalition anticipated at setup determines how many components every ciphertext carries. Their unbounded public-key construction relies on indistinguishability obfuscation and one-way functions. We construct secret-key SDE with parameters independent of the request count, assuming only quantum hardness of plain Decision-LWE with polynomial modulus.

The sites receive the encryption key only after separation and have no earlier encryption oracle. Our stateless scheme encrypts messages in $\{0,1\}^\lambda$ into classical ciphertexts. The modulus-to-noise ratio is polynomial ($Q = n^{64}$, error width $n$). For any polynomial number $q$ of independently issued keys we prove strong anti-piracy, strong-search security and identical-challenge search. The earlier LWE compiler budgets $q_*$ requests by allocating $\lambda q_*^2$ base components. Here only the proof needs a bound. The change from $\forall q_*\,\exists \Pi_{q_*}$ to $\exists \Pi\,\forall q_*$ leaves all four algorithms and their input and output lengths fixed.

If a nonempty coalition could equip even one extra site to decrypt, two sites could recover the same hidden word. A random Clifford basis revealed only after separation limits their joint success. To derive recovery from decryption, we use two-sample privacy of encrypted instructions to bound a squared norm on one ordinary preparation. An operator inequality then controls retries without reapplying privacy to a disturbed state. Transferring an efficient threshold test gives a second scheme with the same guarantees for any polynomial number of exact copies of one deterministically issued pure key. Both results hold for uniform quantum polynomial-time adversaries under the matching uniform assumption. The polynomial costs are large.
\end{abstract}

\vspace{-0.6em}
\begingroup
\footnotesize
\setlength{\parskip}{0pt}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand{\l@section}[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{0.22em \@plus\p@}%
    \setlength\@tempdima{1.7em}%
    \begingroup
      \parindent \z@ \rightskip \@pnumwidth
      \parfillskip -\@pnumwidth
      \leavevmode \bfseries
      \advance\leftskip\@tempdima
      \hskip -\leftskip
      #1\nobreak\hfil \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Statement, Scope, and Security Experiment}\label{sec:statement}

One key should support repeated decryption at one site, yet be hard to divide between two.

\begin{theorem}[Unbounded-collusion secret-key SDE from plain Decision-LWE]\label{thm:main}
Under the quantum Decision-LWE assumption stated below, there exists a single, stateless secret-key single-decryptor encryption scheme with classical ciphertexts and message space $\{0,1\}^\lambda$ that satisfies both strong anti-piracy and strong-search security for any polynomially bounded number of independently issued keys. The encryption key is released after separation, and no encryption oracle is provided before separation. Setup, issuance, encryption, decryption, and all of their input and output lengths are completely independent of the number of keys requested. The construction uses zero obfuscators and no random oracles.
\end{theorem}

\begin{corollary}[Identical pure-key copies and identical-challenge search]\label{cor:copies}
Under the same assumption, there is a second scheme with a single fixed setup and a deterministic pure-state issuance algorithm that attains the same strong anti-piracy and strong-search guarantees for any polynomially bounded number $q$ of exact copies of one pure key, with all setup, key, ciphertext, and algorithm parameters independent of $q$. Both schemes also satisfy identical-challenge search security. See~\eqref{eq:main-security} for the independent-key construction, \eqref{eq:omega-bound}--\eqref{eq:copy-security} for the pure-copy conversion, and~\eqref{eq:common-challenge} for the identical-challenge search game.
\end{corollary}

\medskip
\noindent\fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\emph{Scope.} On a common ciphertext we prove search, not the decision guarantee of Behera, \c{C}akan and Goyal~\cite{BCG26}. We claim neither public-key SDE nor robustness to malformed ciphertexts.
\end{minipage}}\par\smallskip

For secret-key SDE we follow \c{C}akan et~al.~\cite{CGKNY26} (all references to \texttt{arXiv:2510.12626v2}). Their LWE compiler fixes $q_*$ at setup. Here $q$ counts requests, $q_*$ is a proof cap and $Q$ the modulus. Table~\ref{tab:cakan-compare} fixes $\lambda$, not concrete security. At $\lambda=128$ a record takes about $6.62\times10^{74}$ bits (Section~\ref{sec:costs}).

\begin{table}[ht]
\centering
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{1.55in}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Property & \c{C}akan et~al.~\cite{CGKNY26}, \S\S13.3--13.5 (LWE instantiation) & This work (plain Decision-LWE, zero iO) \\
\midrule
Quantifier on collusion count & $\forall q_*\,\exists \Pi_{q_*}$ (scheme depends on bound $q_*$) & $\exists \Pi\,\forall q_*$ (one scheme for every polynomial count) \\
\addlinespace[3pt]
Dependence on $q_*$ & $\lambda q_*^2$ base setups and base ciphertext components; $\lambda$ chosen component keys per issued key & Zero dependence in setup, issuance, encryption, decryption, and all sizes; $L=\lceil\log_2\lambda\rceil$ groups of $K=2^L$ table systems \\
\addlinespace[3pt]
Independently issued keys & Cor.~10 (strong, strong-search); Cor.~13 (identical search) & Eqs.~\eqref{eq:main-security} and~\eqref{eq:common-challenge} (all three games) \\
\addlinespace[3pt]
Exact copies of one pure key & Thm.~21 (bounded, all three games) & Eqs.~\eqref{eq:omega-bound}--\eqref{eq:common-challenge} (unbounded, all three games) \\
\addlinespace[3pt]
Encryption key disclosure & After separation & After separation \\
\addlinespace[3pt]
Pre-separation encryption oracle & Absent & Absent \\
\bottomrule
\end{tabularx}
\caption{Secret-key SDE with a fixed LWE collusion bound versus a single scheme. The unbounded public-key results of \c{C}akan et~al.~\cite{CGKNY26} (Cor.~7 and Thm.~20) instead assume iO and one-way functions.}
\label{tab:cakan-compare}
\end{table}

\subsection{Conventions and hardness assumption}\label{sec:conventions}

We pad smaller inputs so that $\lambda \ge 16$. All honest algorithms have polynomial worst-case time. Fixed fields hold binary integers padded to the indicated length. Write $\up(v) = 2^{\lceil\log_2 v\rceil}$. A negligible function is eventually below every positive inverse polynomial. Distances between classical distributions use total variation distance, equal to half their $\ell_1$ distance. A change of total variation distance $d$ changes any event probability by at most $d$ and the expectation of any real random variable in $[-1,1]$ by at most $2d$, by summing separately over positive and negative parts. These estimates persist under arbitrary identical randomized or quantum postprocessing.

For powers of two $n \ge 1024$, put
\[
 Q = n^{64}, \qquad k = \log_2 Q, \qquad w = n k, \qquad
 D_s(j) = \frac{\exp(-\pi j^2/s^2)}{\sum_{i \in \Z} \exp(-\pi i^2/s^2)}.
\]
For each polynomial sample count, a matrix $A$ of independent uniform columns over $\Z_Q^n$ is given together with either $s^t A + e^t \bmod Q$ or an independent uniform row over $\Z_Q$, where $s$ is uniform in $\Z_Q^n$ and the coordinates of $e$ are independent draws from $D_n$. We assume that the absolute difference in acceptance probabilities is negligible in $n$ for every polynomial-size quantum circuit family with classical nonuniformity. This is ordinary decisional LWE with a polynomial modulus and polynomial modulus-to-noise ratio, using a uniform secret; the exponent $64$ provides ample slack. The assumption concerns polynomial time and a single secret. We use the same circuit convention for the adversary (alternatively, both assumptions and conclusions can incorporate polynomial quantum advice). Our honest algorithms are uniform, and Section~\ref{sec:uniform} proves the corresponding uniform-QPT theorem under uniform-QPT Decision-LWE, with the explicit budget change~\eqref{eq:uniform-delta}.

Write $\Delta_n$ for an upper bound on a \emph{single} such distinguishing advantage for the polynomial circuit and sample budgets used in a comparison; equivalently, take the maximum over the finitely many derived circuits at that dimension, including any fixed classical indices in a hybrid. The base construction uses two padded dimensions ($n_0$ and $n$) and Section~\ref{sec:copies} uses a third ($n_p$), each between $\lambda$ and a fixed polynomial in $\lambda$. Nonuniformity allows selecting the worst preimage of a dimension, hybrid index, and sign. Hence these maxima are negligible in $\lambda$ under the stated assumption, without assuming hardness uniformly across all polynomial budgets simultaneously.

\subsection{Security game}\label{sec:game}

The challenger runs setup to obtain $(\ek, \msk)$. A splitter knowing $1^\lambda$ chooses $q$ in unary, obtains $q$ independent issuances under $\msk$, and sends quantum registers to $N = q + 1$ sites, possibly retaining an environment. The sites may share arbitrary entanglement and classical records. Each site then receives $\ek$ and locally produces a residual program and a unitary circuit for processing a classical ciphertext; there is no communication after separation. We follow Definitions~26--32 and Remark~6 of \cite{CGKNY26}, allowing the following explicit timing convention. In the strong distinguishing (bit) game, each site specifies any two messages $m_{i,0}, m_{i,1} \in \{0,1\}^\lambda$, even locally after release (thus also covering pairs fixed at the split), and is tested on guessing the fair bit selecting which of its two messages is freshly encrypted. In the strong-search game, each site is tested on recovering the uniform plaintext of a fresh ciphertext. Outputs have the specified bit lengths, using a fixed default on syntax errors.

Condition on the classical setup, circuit descriptions, chosen message pairs, and classical records. On site $i$, let $E_i$ be its success effect averaged over one test, so $0 \le E_i \le I$ (with effects compressed onto zero ancillas if necessary). Put $b = 1/2$ in the bit game and $b = 2^{-\lambda}$ in the search game. For every inverse-polynomial gap $g > 0$, the security requirement is
\begin{equation}\label{eq:security-def}
 p_g = \E\,\Tr\!\left[\rho \bigotimes_{i=1}^N \ind_{[b+g,1]}(E_i)\right] = \negl(\lambda),
\end{equation}
where $\rho$ is the conditional joint residual state and spectral projections include the lower endpoint. A smaller dyadic inverse-polynomial gap suffices. The quantifier order is one scheme $\Pi$, every polynomial-time splitter and local processors, and every such gap $g$. The proof also handles $q = 0$. One may fix the count $q$ before setup since no initial public data are delivered; for a randomized count, use its polynomial upper bound $q_*$ in numerical budgets and average over subnormalized branches as specified in Section~\ref{sec:accounting}. The independent all-correct probability is at most $b + g + p_g$ by diagonalizing the tensor product of effects, without altering the test in~\eqref{eq:security-def}.

\subsection{Proof overview}\label{sec:proof-idea}

\begingroup\small
\setlength{\tabcolsep}{4pt}
\noindent\begin{tabularx}{\linewidth}{@{}*{4}{>{\raggedright\arraybackslash}X}@{}}
\toprule
Setup and issuer & Splitter & Separated sites & Proof only \\
\midrule
Trapdoors, label masters, public ABE data and header master & $q$ keys with serials, headers and protected records; no $\ek$ & Local registers, then $\ek$; local tests without communication & Hidden instructions, word checks and retry budgets \\
\bottomrule
\end{tabularx}\par\endgroup\smallskip

Consider a splitter with one key and two sites. It can toss a fair coin and send the intact key to the chosen site. Each site receives the key half the time, but they never both receive it. Even this classical choice illustrates why the proof must start from joint success. The sites may in fact share an entangled state.

If every site could recover an issued word, two sites would have to recover the same one. We therefore hide a fresh word $x\in\{0,1\}^h$ in each record and publish its serial $s\in\{0,1\}^h$. A random Clifford protects the entire record until the header reveals the basis after separation. The difficulty is to turn the ability to decrypt into simultaneous word recovery.

We vary the set of enabled records in serial order. At the boundary a hidden instruction tests a parity of the word, so a Fourier transform can recover a candidate. Polynomial sharing, nonce masks and encrypted permutation programs hide the instructions. Arranging the tables in $L$ groups of $K$ lets us cancel terms whenever one activation is isolated.

Two private samples control a squared norm on one ordinary preparation. A failed attempt can change the state, so we bound retry failure by an operator inequality instead of invoking privacy again. We can then subtract the local failure probabilities from the joint filter success probability, without conditioning on the other sites' outcomes.

\smallskip
\noindent Lemmas~\ref{lem:abe-hiding} and~\ref{lem:table-privacy} give the comparisons in Lemma~\ref{lem:three-ops}. Equations~\eqref{eq:telescope}--\eqref{eq:Prec} lower-bound joint recovery, using short hashes in place of word equality. Lemmas~\ref{lem:tripartite} through~\ref{lem:header-switch} upper-bound it, giving~\eqref{eq:main-security}. For copies, Lemma~\ref{lem:small-range} and symmetrization transfer an efficient test, yielding~\eqref{eq:copy-security}. Both schemes satisfy~\eqref{eq:common-challenge}; the uniform version uses~\eqref{eq:uniform-delta}.

\medskip
\begingroup\small
\noindent\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Honest sizes & $L=\lceil\log_2\lambda\rceil$ groups of $K=2^L$ tables; no count bound in any algorithm. \\
Proof budgets & $q_*$ bounds requests, $g$ sets the test gap, and $r$ sets the list size in the copy comparison. None is a setup input. \\
\bottomrule
\end{tabularx}\par\endgroup

\section{Arithmetic, Sampling, and Branching-Program ABE}\label{sec:abe}

The hidden tables will decide whether a key may decrypt. To enforce that decision with a polynomial modulus we use key-policy attribute-based encryption (ABE) for deterministic branching programs. We build on the bounded-length evaluation and lattice ABE techniques of Gorbunov and Vinayagamurthy~\cite{GV15}, Gorbunov, Vaikuntanathan, and Wee~\cite{GVW13}, Boneh et~al.~\cite{BGGHNSVV14}, Gentry, Peikert, and Vaikuntanathan~\cite{GPV08}, and Micciancio and Peikert~\cite{MP12}. A key encodes a deterministic branching program $P$ on an $a$-bit attribute; output $0$ authorizes decryption. The program length $T$ is the number of layers reading an attribute bit (possibly repeatedly), with two outgoing edges per node; a fixed reading schedule can use dummy reads, and all layer widths are polynomial. We pad the dimension to
\[
 n = \up(\max(1024, \lambda, a, T, \text{message length})).
\]
Larger polynomial padding is harmless. Throughout this section, write $\epsilon_n = 2^{-n}$.

\subsection{Elementary distribution estimates}\label{sec:dist-est}

For a finite uniform input set of size $2^d$ and a random hash into a set of size $M$ with collision probability at most $1/M$ on every pair of distinct inputs, the expected total variation distance from uniform (jointly with the hash description) is at most $\frac{1}{2}\sqrt{M 2^{-d}}$. Indeed, the expected squared $\ell_2$ deviation is the collision probability minus $1/M$, which is at most $2^{-d}$; applying Cauchy--Schwarz twice yields the bound. Given a fixed side value in a set of size $J$ determined by the input, the distance from a uniform hash output independent of that side value is at most $\frac{1}{2}\sqrt{M J 2^{-d}}$: condition on the fibers of the side value, apply the bound to each fiber, and sum by Cauchy--Schwarz. For multiple independent inputs sharing one hash, replacing their outputs sequentially costs the sum of the individual bounds by conditioning on the hash. For binary inputs and uniform matrices modulo $Q$, any differing coordinate has coefficient $\pm 1$, which is a unit modulo $Q$, so the collision probability is exactly $1/M$ even for our composite power-of-two modulus.

The sampler must have a worst-case time bound even in the tails. For a one-dimensional Gaussian of parameter $r \ge n$ centered at $c$, retain all integers $j$ with $|j - c| \le n r$ and assign probabilities by dyadic approximation of the normalized weights to total variation distance at most $2^{-3n}$ from the truncated law. For $r \le n^{40}$, the distance from the full discrete Gaussian is at most $2^{-2n}$. Indeed, the tail sum is at most $2(1 + r)e^{-\pi(n-1)^2}$ by comparison with the integral and $\int_v^\infty e^{-\pi t^2}\,dt \le e^{-\pi v^2}$ for $v \ge 1$, while the nearest integer has weight exceeding $1/2$. All uses have rational $r^2, c$ of polynomial bit length. Concretely, with $J$ retained integers, approximate each unnormalized weight from below to accuracy $2^{-4n}/(16J)$, normalize, round probabilities down to multiples of $2^{-4n-\lceil\log_2 J\rceil}$, and assign leftover mass to the first term. Dividing the total weight error by the original mass and doubling bounds the normalization error. Rounding contributes at most $2^{-4n}$. We enclose $\pi$ via Machin's identity $16\arctan(1/5) - 4\arctan(1/239)$ using alternating Taylor series. For $0 \le t \le 4n^2$, the Taylor remainder of $e^{-t}$ after degree $d - 1$ is at most $t^d / d!$, with $d! \ge (d/e)^d$ by integrating $\log$. Choosing $d \ge 8en^2 + 4n + \lceil\log_2(128J)\rceil$ and enclosing $t$ to $2^{-4n}/(128J)$ suffices since $|\frac{d}{dt} e^{-t}| \le 1$. Rational comparisons determine the truncation endpoints. In particular, implemented errors of width $n$ always have magnitude at most $n^2$.

We also use a bound uniform in the center of the Gaussian: for $r \ge n$,
\begin{equation}\label{eq:poisson}
 \left|r^{-1}\sum_{j \in \Z} e^{-\pi(j-c)^2/r^2} - 1\right|
 \le 2\sum_{l \ge 1} e^{-\pi r^2 l^2} \le 4 e^{-\pi n^2}.
\end{equation}
Indeed, dividing the $1$-periodic function $c \mapsto \sum_{j \in \Z} e^{-\pi(j-c)^2/r^2}$ by $r$ yields Fourier coefficients $e^{-\pi r^2 l^2}$ by integrating translates over $\mathbb{R}$. The Gaussian Fourier transform $F(u) = \int_{\mathbb{R}} e^{-\pi x^2 - 2\pi i u x}\,dx$ satisfies $F'(u) = -2\pi u F(u)$ via differentiation under the integral and integration by parts, with $F(0) = 1$ from the two-dimensional polar integral; absolute convergence justifies these steps. Pointwise equality with the Fourier series follows from Fej\'er summation: averaging partial sums with weights $1 - |l|/m$ for $|l| < m$ produces the kernel $m^{-1}\bigl|\sum_{j=0}^{m-1} e^{2\pi i j t}\bigr|^2$, which integrates to $1$ and converges uniformly to $0$ away from $\Z$, so convolution converges to the continuous function.

\subsection{Short preimages with either trapdoor}\label{sec:preimages}

Let $G \in \Z_Q^{n \times w}$ be the $n$-block gadget matrix whose $i$-th row carries the powers of two $(1, 2, \dots, 2^{k-1})$ in block $i$ and zeros elsewhere. Write $D(V)$ for columnwise binary decomposition modulo $Q$, so $G D(V) \equiv V \pmod Q$. Suppose that a public matrix, up to a column permutation, takes the form
\[
 F = [C \mid C H + G] \in \Z_Q^{n \times d},
\]
with $w$ last columns, total column dimension $d = 10w$, and integer trapdoor matrix $H$ satisfying $\|H\|_{\max} \le 2n^3$. To solve $F z \equiv u \pmod Q$, change coordinates by the unimodular integer transformation $(a, b) \mapsto (a - H b, b)$. Before the change, a coset representative is $(0, D(u))$, and an integer basis of the kernel $\Lambda_Q^\perp([C \mid G])$ consists of $(e_j, D(-C e_j))$ for each column $j$ of $C$ together with $(0, v)$ where $v$ runs over the blockwise gadget kernel vectors $2 e_i - e_{i+1}$ within each $k$-coordinate block and $2 e_k$ at the end of each block (in local block indices). Subtracting the first group of columns clears all coordinates in $a$, and the second group spans $\Lambda_Q^\perp(G)$ over $\Z$ by clearing binary digits from least to most significant, each subsequent digit becoming even after the preceding ones are cleared.

For $n \ge 1024$, we have $w \le n^2$ and $d \le n^3$. Both the coordinate change and its inverse have operator norm at most $1 + 2 d n^3$ by the Frobenius bound. Before the change, the basis matrix and its inverse have operator norm at most $3d + 3$, using the block-triangular structure and $\|(2I - \mathrm{shift})^{-1}\| \le 1$ from the geometric series. Consequently, both the transformed basis matrix and its inverse have operator norm at most $n^{10}$, so every Gram--Schmidt vector $b_i^*$ has Euclidean length in $[n^{-10}, n^{10}]$ (for the lower bound, pair $b_i$ with the $i$-th row of the inverse basis, which vanishes on earlier columns and pairs to $1$ with $b_i$).

The sampler uses Gaussian parameter $\sigma = n^{14}$. Starting from the transformed coset origin $z$, it processes the basis columns $b_i$ in reverse order: at step $i$, it adds $j b_i$, where $j$ is sampled from the implemented one-dimensional discrete Gaussian of width $\sigma / \|b_i^*\|$ centered at $-\langle z, b_i^*\rangle / \|b_i^*\|^2$. Subsequent updates preserve the orthogonal projection onto $b_i^*$. The ideal probability of each final lattice vector $z$ is proportional to $\exp(-\pi \|z\|^2 / \sigma^2)$ up to the product of the reciprocal normalizer deviations in~\eqref{eq:poisson}. Comparing the maximum and minimum deviations gives total variation distance at most
\[
 \left(\frac{1 + 4 e^{-\pi n^2}}{1 - 4 e^{-\pi n^2}}\right)^d - 1 + d\,2^{-2n} \le \epsilon_n,
\]
using $d \le n^3$, $\log((1+t)/(1-t)) \le 4t$ for $0 \le t \le 1/2$, and $e^u - 1 \le 2u$ for $0 \le u \le 1$. Thus the sampler output is within $\epsilon_n$ of a basis-independent coset distribution. Every implemented sample has Euclidean norm at most $\sqrt{d}\,n\sigma \le n^{17}$. All centers and squared lengths are rational; minors have polynomial bit length by the determinant expansion, and each update increases bit length by at most a polynomial due to the norm and truncation bounds. This yields a fixed polynomial-time preimage sampler.

\subsection{Setup, key generation, encryption, and decryption}\label{sec:abe-scheme}

The two column counts are $m = 8w$ and $d_A = 9w$. Setup samples a uniform matrix $A_0 \in \Z_Q^{n \times m}$ and a uniform binary matrix $R \in \{0,1\}^{m \times w}$. It publishes $A = [A_0 \mid A_0 R + G] \in \Z_Q^{n \times d_A}$, independent uniform matrices $B_l^{\mathrm{input}} \in \Z_Q^{n \times w}$ for each attribute bit $l \in [a]$, and uniform columns $u_j \in \Z_Q^n$ for each message bit $j \in [\ell]$, and keeps $R$.

To encrypt a message $m' \in \{0,1\}^\ell$ under attribute $v \in \{0,1\}^a$, draw a fresh uniform row $s^t \in \Z_Q^{1 \times n}$, independent implemented errors $e \in \Z^{d_A}$ and $e'_j \in \Z$ of parameter $n$, and independent fresh uniform binary matrices $R'_l \in \{0,1\}^{d_A \times w}$. Output $v$ together with
\[
 c_A = s^t A + e^t, \qquad
 c_l^{\mathrm{input}} = s^t (B_l^{\mathrm{input}} + v_l G) + e^t R'_l, \qquad
 c'_j = s^t u_j + e'_j + (Q/2) m'_j \pmod Q.
\]

For a deterministic branching program $P$, evaluate a matrix $B_P \in \Z_Q^{n \times w}$ (and, during decryption, an evaluated row $c_P \in \Z_Q^{1 \times w}$) bottom-up from terminals to the root. At a terminal node of output value $f \in \{0,1\}$, set $B = -f G \bmod Q$ and $c = 0$. At an internal node testing attribute bit $l$ with child results $(B_0, c_0)$ and $(B_1, c_1)$, set
\begin{equation}\label{eq:bp-eval}
 Z = D(B_0 - B_1), \qquad
 B = B_0 + B_l^{\mathrm{input}} Z, \qquad
 c = c_{v_l} + c_l^{\mathrm{input}} Z \pmod Q,
\end{equation}
where $c_{v_l}$ denotes the selected \emph{child} row and $B_l^{\mathrm{input}}, c_l^{\mathrm{input}}$ are the public matrix and ciphertext component for attribute bit $l$. Key generation uses only the $B$ recursion: it outputs $P$ together with independent short solutions $z_j \in \Z^{10w}$ to $[A \mid B_P] z_j \equiv u_j \pmod Q$, sampled via Section~\ref{sec:preimages} by placing the $A_0 R + G$ block last and padding $R$ with $w$ zero rows for $B_P$. Decryption rounds $c'_j - [c_A \mid c_P] z_j \bmod Q$ to the nearer of $0$ and $Q/2$ on $\Z_Q$.

By bottom-up induction on~\eqref{eq:bp-eval}, since $G Z \equiv B_0 - B_1 \pmod Q$, at every node whose subprogram computes $f(v)$ we have
\[
 c = s^t (B + f(v) G) + \text{error} \pmod Q,
\]
with error infinity norm at most $T w d_A n^2$ at the root (each layer adds $e^t R'_l Z$, whose entries have magnitude at most $w d_A n^2$). When $P(v) = 0$, the total decryption noise magnitude is at most
\[
 n^2 + \sqrt{d}\,n^{17}(1 + T w d_A) n^2 < n^{29} < Q/4.
\]
Hence decryption is exact on every authorized attribute under the finite sampler.

\subsection{Selective hiding}\label{sec:abe-hiding}

\begin{lemma}[Selective payload hiding]\label{lem:abe-hiding}
Fix the challenge attribute $v \in \{0,1\}^a$ and $q$ branching programs $P_1, \dots, P_q$ before the ABE public parameters are generated. Whenever $P_i(v) = 1$ for every $i \in [q]$, replacing a single challenge encryption of an arbitrary message $m' \in \{0,1\}^\ell$ (which may be chosen adaptively after seeing the public parameters and all $q$ keys) by an encryption of $0^\ell$ changes the acceptance probability of any efficient experiment by at most
\begin{equation}\label{eq:abe-beta}
 \beta = 2\Delta_n + 2(12 + 2 q \ell)\epsilon_n.
\end{equation}
Arbitrary efficient processing, including coherent execution of ordinary ABE encryption, is permitted.
\end{lemma}

\begin{proof}
We first remove the sampler's dependence on the choice of basis. By Section~\ref{sec:dist-est}, the published matrix $A = [A_0 \mid A_0 R + G]$ is within total variation distance $\frac{w}{2}\sqrt{Q^n 2^{-m}}$ of uniform. Replacing all real key vectors by the basis-independent coset distribution of Section~\ref{sec:preimages} costs $q \ell \epsilon_n$. As the matrices change, we retain this coset law whenever defined and use a fixed default otherwise.

Next switch $A$ to uniform, draw independent uniform binary matrices $R_l \in \{0,1\}^{d_A \times w}$, and set
\[
 B_l^{\mathrm{input}} = A R_l - v_l G \pmod Q, \qquad
 c_l^{\mathrm{input}} = c_A R_l \pmod Q
\]
for every $l \in [a]$. In the real-noise distribution, conditioning on the error vector $e$ first and applying Section~\ref{sec:dist-est} columnwise with side information $e^t R_l$ (whose coordinates lie in $[-d_A n^2, d_A n^2]$, a set of size $2 d_A n^2 + 1$), this switch changes the joint distribution of $(A, \{B_l^{\mathrm{input}}, c_l^{\mathrm{input}}\}_l)$ by at most
\[
 \frac{a w}{2}\sqrt{Q^n (2 d_A n^2 + 1) 2^{-d_A}},
\]
because replacing $A R_l$ by uniform leaves the exact original distribution of the noise inner products $e^t R'_l$.

We now track the simulated trapdoor bottom-up across every layer of a branching program $P$. At a terminal node of value $f \in \{0,1\}$, we have $B = -f G = A \cdot 0 - f G$ and $c = 0 = c_A \cdot 0$, so the invariant
\[
 B = A S - f(v) G \pmod Q, \qquad c = c_A S \pmod Q
\]
holds with $S = 0 \in \Z^{d_A \times w}$ and $\|S\|_{\max} = 0$. At an internal node of depth $t \le T$ testing attribute bit $l$, assume inductively that child $b \in \{0,1\}$ computes $f_b(v)$ and satisfies $B_b \equiv A S_b - f_b(v) G \pmod Q$, $c_b \equiv c_A S_b \pmod Q$, with integer entries of $S_b$ in $[0, (t-1)w]$. By~\eqref{eq:bp-eval}, $Z = D(B_0 - B_1) \in \{0,1\}^{w \times w}$ satisfies $G Z \equiv B_0 - B_1 \pmod Q$, so
\begin{align*}
 B &= B_0 + B_l^{\mathrm{input}} Z
    = B_0 + (A R_l - v_l G) Z \\
   &\equiv B_0 - v_l (B_0 - B_1) + A R_l Z
    = B_{v_l} + A R_l Z \\
   &\equiv A(S_{v_l} + R_l Z) - f_{v_l}(v) G \pmod Q.
\end{align*}
Hence the exact simulated-trapdoor recursion is
\[
 S = S_{v_l} + R_l Z,
\]
selecting the active child trapdoor $S_{v_l}$ (rather than $S_0$ unconditionally). Simultaneously, the evaluated ciphertext row satisfies
\[
 c = c_{v_l} + c_l^{\mathrm{input}} Z \equiv c_A S_{v_l} + c_A R_l Z = c_A (S_{v_l} + R_l Z) = c_A S \pmod Q.
\]
To illustrate why selecting $S_{v_l}$ is essential at depth $\ge 2$, consider the two-layer program $P(v_1, v_2) = v_1 \land v_2$ evaluated at $v = (1,1)$: child $0$ is terminal $0$ ($B_0 = 0, S_0 = 0$), while child $1$ tests $v_2$ with $B_1 \equiv A R_2 - G \pmod Q$ and $S_1 = R_2$; even when $R_1 = 0$, the root yields $B \equiv B_1 \equiv A R_2 - G \pmod Q$ and $S = S_1 + R_1 Z = R_2$, matching $B \equiv A S - G \pmod Q$ identically (whereas using $S_0 + R_1 Z$ would falsely give $S = 0$ and disagree whenever $A R_2 \not\equiv 0 \pmod Q$).

Because $R_l \in \{0,1\}^{d_A \times w}$ and $Z \in \{0,1\}^{w \times w}$ are binary, every entry of $R_l Z$ lies in $[0, w]$, so by induction all integer entries of $S$ at depth $t$ lie in $[0, t w]$ and the root matrix $S_P$ satisfies $\|S_P\|_{\max} \le T w \le n^3 \le 2 n^3$, preserving the exact norm bound of Section~\ref{sec:preimages} with all parameters, modulus $Q = n^{64}$, and Gaussian widths completely unchanged. At the root, $B_P + P(v) G - A S_P \equiv 0 \pmod Q$, equivalently
\[
 [A \mid -(B_P + P(v) G)] \begin{pmatrix} S_P \\ I_w \end{pmatrix} \equiv 0 \pmod Q.
\]
For every unauthorized key ($P(v) = 1$), we have $B_P \equiv A S_P - G \pmod Q$, so negating the last $w$ columns gives
\[
 [A \mid -B_P] \equiv [A \mid A(-S_P) + G] \pmod Q,
\]
which has the exact trapdoor form $F = [C \mid C H + G]$ of Section~\ref{sec:preimages} with $C = A$ and $H = -S_P$ ($\|H\|_{\max} \le T w \le 2 n^3$). Sampling preimages for $[A \mid -B_P]$ via Section~\ref{sec:preimages} and negating their last $w$ coordinates produces solutions to $[A \mid B_P] z_j \equiv u_j \pmod Q$ whose distribution is within $q \ell \epsilon_n$ of the basis-independent coset law, since coordinate negation is an isometry.

Finally, embed a single Decision-LWE sample matrix $[A \mid (u_j)_{j=1}^\ell]$ and its challenge row as $c_A$ and the unshifted ciphertexts $c'_j$. Replacing the implemented discrete Gaussian errors by ideal $D_n$ errors costs at most $(d_A + \ell) 2^{-2n}$. When the challenge row is uniform, the message shifts $(Q/2) m'_j$ are completely hidden because the entries corresponding to $u_j$ are independent uniforms, even when $m'$ is chosen adaptively after seeing the public parameters and keys. Reversing the identical sequence of hybrids for the all-zero message $0^\ell$ yields~\eqref{eq:abe-beta}, since each displayed leftover-hash and Gaussian-approximation term is at most $\epsilon_n$ by $Q^n = 2^w$, $a, T, \ell \le n$, and $w \le n^2$. Note that the ABE public parameters and program graph suffice to recompute~\eqref{eq:bp-eval}; they can be included as part of the encryption key released after separation.
\end{proof}

\section{Hidden Instruction Tables for an Arbitrary List of Records}\label{sec:tables}

One master string must serve any polynomial number of classical tables. Honest encryption draws from a public distribution $U$. The proof instead needs a private sampler $V_p$ that acts on an instruction $p$. Each table, associated with a pair $(s, x)$, computes one bit, with $1$ meaning enabled. We require three properties:
\begin{enumerate}
\item A public input enables an honest table except with negligible probability; a private input from $V_p$ computes $p(s, x)$ except with negligible probability.
\item A single private input enabling every issued table is computationally indistinguishable from $U$, given all issued tables.
\item Two independently sampled private inputs under the same master can have their instructions replaced by any other pair of instructions that agree with them on the entire issued list, with negligible change in the acceptance probability of any efficient distinguisher.
\end{enumerate}
Only the second property compares a private sample to $U$; we never switch a sample to $U$ in the presence of a second private sample from the same table system.

\subsection{Parameters and addresses}\label{sec:table-params}

The common length is $h = 4\lambda$. Each serial $s$ and hidden word $x$ is an $h$-bit string, drawn uniformly and independently per issuance. For $t, r \in \{0,1\}^h$ and $c \in \{0,1\}$, define the instruction predicate
\begin{equation}\label{eq:policy}
 p_{t,r,c}(s, x) = [s > t] + [s = t]\bigl(1 + c + \langle r, x \rangle\bigr) \in \{0,1\}
\end{equation}
in characteristic two, using lexicographic order (most significant bit first). Treating $s, x$ as fixed table constants, the indicator $[s > t]$ is the polynomial $\sum_{i:\,s_i=1} (1 + t_i)\prod_{j < i}(1 + s_j + t_j)$, since only the first mismatching bit contributes, while $[s = t]$ is the full product $\prod_{j=1}^h (1 + s_j + t_j)$. Hence $p_{t,r,c}(s, x)$ has total degree at most $h + 1$ in $(t, r, c)$. The all-enabled instruction is $(0^h, 0^h, 0)$ (which evaluates to $1$ on every $s \neq 0^h$ and on $s = 0^h$ since $1 + 0 + 0 = 1$).

The degree bound determines the number of rows. We use
\[
 D = (h + 2)\lambda, \qquad J = D + 1, \qquad f = \up(J + 1), \qquad
 B = \up(16 J), \qquad H = 2\lambda + 1.
\]
Work over the finite field $\F$ of order $f$ with $J$ fixed distinct nonzero evaluation points $\xi_1, \dots, \xi_J \in \F^\times$ in binary order. For an explicit uniform representation, select the first monic irreducible polynomial of degree $d_f = \log_2 f$ over $\F_2$ by trial division. (Existence is elementary: in a splitting field of $X^{2^{d_f}} - X$, obtained by repeatedly adjoining roots of irreducible factors, the roots are distinct by the derivative test and form a field via Frobenius and inversion; roots of Frobenius orbit length $< d_f$ lie in $\bigcup_{1 \le j \le \lfloor d_f/2\rfloor} \{X^{2^j} - X = 0\}$, which has strictly fewer than $2^{d_f}$ elements for $d_f \ge 2$, and the minimal polynomial of any length-$d_f$ orbit has $\F_2$ coefficients and is irreducible; degree $1$ is immediate.)

One table system consists of $H$ independent repetitions, each with $J$ rows and $B$ cells per row. An input selects one uniform cell in each row and supplies $3h + 1$ variable labels for that cell; each label consists of a selector in $\F$ and a vector in $\Z_{Q_0}^{n_0}$, where $Q_0 = n_0^{64}$ and $n_0$ is fixed below. The public input distribution $U$ uses independent uniform cell indices and independent uniform labels everywhere. The shared label master stores, independently for every repetition, row, cell, and variable, a uniform permutation $\pi$ of $\F$ together with a uniform vector $k_b \in \Z_{Q_0}^{n_0}$ for every selector $b \in \F$. The valid label of a field element $z \in \F$ is $(\pi(z), k_{\pi(z)})$.

To run the private sampler $V_p$, independently in each repetition share each of the $2h + 1$ coordinates of $p = (t, r, c)$ via an independent polynomial of degree at most $\lambda$ over $\F$ whose constant term is that coordinate and whose remaining coefficients are uniform; denote their joint evaluation by $z(X)$. Draw an independent uniform nonce $u \in \F^h$. At row $j \in [J]$, choose a uniform cell independently (even across distinct samples) and output the valid labels of $(z(\xi_j), u)$ for that cell. Given the master, all samplers use fixed-length fair coins.

\subsection{The encrypted computation inside a table}\label{sec:table-comp}

For each issued table and each repetition, sample independent polynomials $A_0, \dots, A_h \in \F[X]$ of degree at most $\lambda$ with all coefficients uniform, and independent polynomials $R_0, \dots, R_h \in \F[X]$ of degree at most $D$ with zero constant term and uniform remaining coefficients. Put $u_0 = 1$. Using the same polynomials across all cells in this repetition of this table, the function computed at a cell in row $j$ is
\begin{equation}\label{eq:table-poly}
 y_j = \left(\sum_{i=0}^h u_i A_i(\xi_j)\right) p_{z(\xi_j)}(s, x)
       + \sum_{i=0}^h u_i R_i(\xi_j),
\end{equation}
where $p_z(s, x)$ evaluates the polynomial~\eqref{eq:policy} at arbitrary elements of $\F$. For any valid private input, $(y_1, \dots, y_J)$ are the evaluations of a polynomial of degree at most $D$. The evaluator interpolates this polynomial at $0$ using the fixed Lagrange weights $\prod_{l \neq j} \xi_l / (\xi_l - \xi_j)$ (valid because the Lagrange basis reproduces all $J$ values and a nonzero degree-$D$ polynomial has at most $D$ roots). The repetition outputs $1$ if the interpolated constant term is nonzero and $0$ otherwise; the system enables if a strict majority of its $H$ repetitions output $1$. In particular, a disabled instruction produces constant term $0$, whereas an enabled instruction produces a uniform constant term $\sum_{i=0}^h u_i A_i(0) \in \F$.

To ensure that even the \emph{format} of an accessed table path is indistinguishable from uniform, we implement~\eqref{eq:table-poly} as an encrypted randomized permutation program. Set
\[
 W = f^2 (h + 3), \qquad
 L_0 = (2h + 3)(h + 1)(2(h + 2) + 1), \qquad
 b_0 = 4\lambda + \lceil\log_2 W\rceil,
\]
\[
 M_0 = L_0 W b_0, \qquad
 n_0 = \up(\max(1024, \lambda, M_0)).
\]
The program operates on $W$ states representing a triple $(\text{accumulator} \in \F,\; \text{product} \in \F,\; \text{zero-count} \in \Z_{h+3})$, starting from $(0, 1, 0)$. Expand~\eqref{eq:table-poly} into $(2h + 3)(h + 1)$ additive terms (padding with zero coefficients): the first part has $h$ comparison terms and $h + 2$ equality/parity terms multiplied by $h + 1$ nonce terms, and the second part has $h + 1$ mask terms. Each term has a fixed constant coefficient and at most $h + 2$ factors, each a function of a single input variable; pad shorter terms with factor $1$ so the syntactic sequence of $L_0$ variable reads is public and independent of $(s, x)$ (using the first variable for dummy reads). For each term, process its factors in order (multiplying the product register by a nonzero factor, or incrementing the zero-count on a zero factor), add $\text{constant} \times \text{product}$ to the accumulator iff the zero-count is $0$, and then reverse the factor steps. Each step is a permutation for fixed input, no zero-count wraps around, and the final accumulator is $y_j$.

Partition the $W$ states into $f$ equal blocks indexed by the accumulator value. Independently for each cell and table, randomize the step permutations $M_l(a)$ ($1 \le l \le L_0$) as
\[
 \widetilde{M}_l(a) = S_l M_l(a) S_{l-1}^{-1} \qquad (1 \le l \le L_0),
\]
where $S_0$ is uniform among permutations fixing the initial state, $S_{L_0}$ is uniform among permutations preserving every accumulator block, and $S_1, \dots, S_{L_0-1}$ are independent uniform permutations of $[W]$. For any fixed input path, the resulting sequence of $L_0$ transitions is distributed uniformly subject solely to mapping the initial state into block $y_j$: $S_{L_0}$ makes the final state uniform in block $y_j$, $S_0$ makes the overall composite permutation uniform among those mapping the initial state to that final state (the stabilizer acts simply transitively by right multiplication), and given the composite, the first $L_0 - 1$ randomized transitions are independent uniform by solving sequentially for $S_1, \dots, S_{L_0-1}$. This holds even when the program reads the same variable repeatedly.

Represent each permutation bijectively by its Fisher--Yates swap sequence of radix choices in $[W], [W-1], \dots, [1]$ in a fixed composition order. Encode each digit in $\{0, \dots, d-1\}$ as a uniform $b_0$-bit integer congruent to it modulo $d$, decoded by reduction modulo $d$. For a uniform permutation, the encoded bitstring has total variation distance at most $W 2^{-4\lambda}$ from uniform (each uniform $b_0$-bit integer induces a residue within distance $d/2^{b_0}$ of uniform, and the conditional lift is exact).

At each transition $l \in [L_0]$, store all $f$ encoded permutations ordered by the selector of the variable read at step $l$. Encrypt each bit $m \in \{0,1\}$ of the entry for selector $b$ under the selector's key vector $k_b$ using a fresh uniform $a \in \Z_{Q_0}^{n_0}$, an independent uniform dither $d \in [-Q_0/4, Q_0/4 - 1]$, and an independent implemented Gaussian error $e$ of width $n_0$:
\[
 \bigl(a,\; a^t k_b + (Q_0/2) m + d + e \bmod Q_0\bigr).
\]
To evaluate a bit given a vector $k$, subtract $a^t k \bmod Q_0$ and test which translated half-interval contains the residue; then apply the decoded swaps and read the final accumulator block. Under the matching vector $k_b$, a single bit errs with probability at most $2 n_0^2 / Q_0$ (counting boundary dithers within $|e| \le n_0^2$). Under \emph{independent uniform} encoded bits, $(Q_0/2)m + d \bmod Q_0$ is uniform on $\Z_{Q_0}$ even given $k_b$ and $e$. For any \emph{unrevealed} vector $k_b$, all pairs encrypted under $k_b$ across every issued table can simultaneously be replaced by independent uniform pairs at the cost of a single Decision-LWE comparison at dimension $n_0$ plus the Gaussian approximation error (embed the LWE row, then add the already-determined half-shifts and dithers); distinct exposed selectors use independent keys.

Evaluating a table is a polynomial-size deterministic branching program. Unrolling loops over repetitions, rows, transitions, swaps, digit bits, and dot-product coordinates, the state carries the cell index, selector, permutation state, swap residue, and $\Z_{Q_0}$ accumulator (with $Q_0 = n_0^{64} = \poly(\lambda)$), while the stored constants $(a, \text{second component})$ are hardwired into transitions. Reading each coordinate bit-by-bit updates the dot product modulo $Q_0$; each digit is reduced modulo its radix to apply the swap, maintaining the interpolation sum in $\F$ and the count of nonzero repetitions. All registers have polynomial ranges and there are constantly many of them, so their Cartesian product has polynomial width, with a public bit-reading schedule independent of $(s, x)$. One may set the per-system attribute length and branching-program depth to
\begin{align*}
 a_0 &= H J\bigl(\log_2 B + (3h + 1)(\log_2 f + n_0 \log_2 Q_0)\bigr), \\
 T_0 &= H J\bigl(\log_2 B + L_0(\log_2 f + W b_0 n_0 \log_2 Q_0)\bigr).
\end{align*}
Unused binary encodings of state registers receive fixed default transitions.

\subsection{Correctness and finite randomness}\label{sec:table-correctness}

A private repetition errs with probability at most $1/f + 2 J M_0 n_0^2 / Q_0 \le 1/16$ by a union bound over all bit encryptions on the true path (independent of downstream decoding errors). For a public input $U$, compare each supplied vector with the master's vector $k_b$ for the selected selector $b$: except with probability at most $J(3h + 1) 2^{-n_0}$, every difference has at least one odd coordinate. Conditioned on the labels, permutations, and encoded bits, the fresh dot products with those differences are independent uniform elements of $\Z_{Q_0}$, making every decrypted bit uniform. Replacing their modulo-$d$ residues by uniform digits costs at most $J L_0 W 2^{-4\lambda}$; uniform permutations then yield independent uniform output blocks and hence a uniform interpolated constant term. Thus the public repetition error is at most
\[
 \frac{1}{f} + J(3h + 1) 2^{-n_0} + J L_0 W 2^{-4\lambda} \le \frac{1}{16}
\]
for all sufficiently large $\lambda$ (specifically $\lambda \ge 64$). Indeed, for $\lambda \ge 16$, direct bounds give $J \le 5\lambda^2$, $f \le 16\lambda^2$, $L_0 \le 405\lambda^3$, and $W \le 1280\lambda^5$; since $n_0 \ge 4\lambda$, the two terms after $1/f$ sum to at most $2^{23}\lambda^{10} 2^{-4\lambda}$, which is below $1/32$ at $\lambda = 64$ and strictly decreases thereafter by ratio $((\lambda+1)/\lambda)^{10}/16$, while $2 J M_0 n_0^2 / Q_0 \le 2 / n_0^{60}$. By independence across the $H$ repetitions for a fixed record, enumerating subsets of size at least $H/2$ bounds either error by $2^H (1/16)^{H/2} \le 2^{-H}$.

For non-power-of-two ranges (Fisher--Yates shuffles, block-preserving permutations and digit lifts), we sample by rejection from the next power of two. After $8\lambda$ unsuccessful draws the sampler returns a fixed default, at statistical cost at most $2^{-8\lambda}$ per draw from the target range. Uniformity refers to the uncapped experiment. Section~\ref{sec:accounting} accounts for the caps jointly; the bounds already include Gaussian approximation errors.

\subsection{\texorpdfstring{T\kern.01em wo}{Two} privacy comparisons}\label{sec:table-privacy}

We count selector keys separately from the encrypted bits that use them. Write
\[
 C_0 = H J B (3h + 1) f, \qquad
 C_1 = q H J B f M_0, \qquad
 \zeta = C_0 \Delta_{n_0} + C_1 2^{-2 n_0},
\]
and define
\begin{equation}\label{eq:d1-d2}
\begin{split}
 d_1 &= 2\zeta + q H J L_0 W 2^{-4\lambda}, \\
 d_2 &= 2\zeta + H\bigl(16^{-(\lambda+1)} + f^{-h}\bigr).
\end{split}
\end{equation}
The bounds below apply to acceptance-probability differences for arbitrary efficient distinguishers knowing the list of $(s, x)$ pairs and fixed instructions selected before generating the system, with the label master withheld (subject to the finite-rejection adjustment in Section~\ref{sec:accounting}).

\begin{lemma}[One-sample and two-sample table privacy]\label{lem:table-privacy}
Under Decision-LWE at dimension $n_0$:
\begin{enumerate}
\item \emph{(One sample.)} For any instruction $p$ enabling every issued record, the joint view of all $q$ tables and one sample from $V_p$ is indistinguishable from all $q$ tables and one sample from $U$, with advantage at most $d_1$.
\item \emph{(Two samples.)} For any two pairs of instructions $(p_1, p_2)$ and $(p'_1, p'_2)$ such that $p_1(s, x) = p'_1(s, x)$ and $p_2(s, x) = p'_2(s, x)$ on every issued record $(s, x)$, the joint view of all $q$ tables and independent samples from $(V_{p_1}, V_{p_2})$ is indistinguishable from all $q$ tables and independent samples from $(V_{p'_1}, V_{p'_2})$, with advantage at most $d_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{One sample.} Only the private sample discloses selector vectors from the master. For the all-enabled instruction $p$, we replace every table entry encrypted under an unrevealed selector vector by independent uniform pairs; in the public-input world $U$, we replace every entry (as $U$ is independent of the master). Each sequence costs at most $\zeta$, since there are $C_0$ vector keys and $C_1$ encrypted bit pairs (which keys are revealed can be fixed before sampling vectors, and public inputs require no conditioning to avoid keys). In the private world, the revealed labels are independent uniforms because each variable in each cell uses an independent permutation $\pi$ and independent vectors. Conditioned on the shares and nonce, the $J$ outputs~\eqref{eq:table-poly} of each table are jointly uniform over $\F^J$: the mask polynomial $\sum_i u_i R_i$ supplies all $D$ nonconstant coefficients uniformly, and $\sum_i u_i A_i(0)$ supplies an independent uniform constant coefficient whenever $p(s, x) = 1$. This holds independently across tables and repetitions. By Section~\ref{sec:table-comp}, all revealed path permutations are therefore independent uniform without any final-block restriction. Replacing their lifted swap digits by uniform bitstrings costs at most $q H J L_0 W 2^{-4\lambda}$, after which the independent half-interval dithers make every revealed pair uniform over $\Z_{Q_0}^{n_0 + 1}$ even given its vector key. The two distributions now coincide, establishing $d_1$.

\emph{Two samples.} Within a repetition, call a row \emph{common} if the two samples select the same cell (probability $1/B$ per row). The probability of strictly more than $\lambda$ common rows is at most $\binom{J}{\lambda+1} B^{-(\lambda+1)} \le 16^{-(\lambda+1)}$ since $B \ge 16 J$. The two independent nonces $u, u' \in \F^h$ coincide with probability $f^{-h}$. Condition on the complement of both bad events across all $H$ repetitions, charging $H(16^{-(\lambda+1)} + f^{-h})$ once. At every common cell, we may expose all label secrets, both input values, all table polynomial evaluations at that row, and the full local cell randomness: evaluations of each degree-$\lambda$ sharing polynomial on at most $\lambda$ distinct nonzero points are uniform and independent of its constant term (factoring out the nonzero evaluation points reduces to Lagrange interpolation on the nonconstant coefficients), the same holds for the mask polynomials $R_i$, and the distinct-nonce distribution is identical in both worlds.

At all noncommon cells, replace every table entry encrypted under an unrevealed key by independent uniform pairs on both sides, at total cost $2\zeta$. Each noncommon cell now has at most one revealed path, whose labels are uniform and independent of the underlying input. Fix all common-row evaluations, both complete sharing polynomials, and both distinct nonces $u \neq u'$. Because $u \neq u'$, the vectors $(1, u)$ and $(1, u')$ in $\F^{h+1}$ are linearly independent. At degree $0$, the two linear combinations $\sum_i u_i A_i(0)$ and $\sum_i u'_i A_i(0)$ are independent uniform elements of $\F$, even conditioned on the at most $\lambda$ common-row evaluations (by the same interpolation argument including $0$). Likewise, the two combinations $\sum_i u_i R_i$ and $\sum_i u'_i R_i$ are independent uniform degree-$D$ polynomials with zero constant term and the prescribed common-row evaluations: subtracting any fixed extension of those evaluations leaves a vector space on which the pair of linear combinations is a rank-$2$ linear image of independent uniform coefficients, independent of $\{A_i\}$.

Consequently, for every table, the two full output polynomials~\eqref{eq:table-poly} are independent uniform polynomials of degree at most $D$ subject only to their common-row values and their constant terms, where each constant term is $0$ if disabled and uniform in $\F$ if enabled. This law depends exclusively on the two enabled bits $(p_1(s,x), p_2(s,x))$ and no longer involves the secret instruction shares away from common rows; independence across tables holds given the shares. The randomized transitions along revealed paths in noncommon cells (including exact digit lifts) are completely determined in law by these output values. Changing $(p_1, p_2)$ to $(p'_1, p'_2)$ while preserving all enabled bits on the issued list therefore leaves the remaining distribution identical, yielding $d_2$. In particular, this covers passing from $(p, p)$ to $(p_1, p_2)$, and never licenses revealing a third sample under the same master.
\end{proof}

\section{Protecting an Arbitrary Classical Record During Separation}\label{sec:clifford}

A splitter that could read a classical record could send it to both sites. We therefore encode the entire record in a random basis and delay its disclosure. We derive the needed bound in the Pauli and Clifford framework of Section~\ref{sec:literature}.

\subsection{A binary measurement bound}\label{sec:binary-bound}

\begin{lemma}[Tripartite observable overlap bound]\label{lem:tripartite}
Let $A_j, B_j, C_j$ be Hermitian unitaries on three finite-dimensional factors $\mathcal{H}_1, \mathcal{H}_2, \mathcal{H}_3$, indexed by a classical question $j$ with any probability law. For any tripartite state, the probability that the three sign outcomes agree is at most
\begin{equation}\label{eq:tripartite}
 \frac{1}{2} + \frac{1}{2}\sqrt{\E_{j,k}\bigl|\Tr(A_j A_k)\bigr|},
\end{equation}
where $j$ and $k$ are independent draws from the question law.
\end{lemma}

\begin{proof}
General binary POVMs on $\mathcal{H}_2$ and $\mathcal{H}_3$ dilate to Hermitian unitaries by writing each effect $P$ via the isometry $(\sqrt{P}, \sqrt{I-P})$ extended to a unitary on a common finite ancilla followed by a sign measurement. Suppressing tensor identities, put $B = \E_j A_j B_j$, $C = \E_j A_j C_j$, and $D = \E_j B_j C_j$, all contractions. Expanding the event that all three signs coincide gives the winning effect $(I + B + C + D)/4$. Let its maximum eigenvalue be $1/2 + \delta$ with $\delta > 0$ and unit eigenvector $v$ (existence follows from the finite-dimensional spectral theorem by maximizing the real quadratic form on the unit sphere and inducting on the orthogonal complement).

To avoid inverting a possibly singular operator, write $K = I - D \succeq 0$ and $L = 4\delta I + K \succ 0$. The eigenvalue equation reads $(B + C) v = L v$. Moreover, $K \pm (B - C) = \E_j (I \pm A_j B_j)(I \mp A_j C_j) \succeq 0$, being averages of products of commuting positive semidefinite operators. Thus the block operator $\begin{pmatrix} K & B - C \\ B - C & K \end{pmatrix}$ is positive semidefinite (test on $(u_1, u_2)$ via $u_1 \pm u_2$). Increasing the lower-right block from $K$ to $L \succ 0$ preserves positivity; testing on $(u, -L^{-1}(B - C)u)$ yields the Schur-complement inequality
\[
 (B - C) L^{-1} (B - C) \preceq K,
\]
without ever inverting the potentially singular matrix $K$. Subtracting its quadratic form at $v$ from $\langle v, (B+C) L^{-1} (B+C) v \rangle = \langle v, L v \rangle = 4\delta + \langle v, K v \rangle$ gives
\[
 4\delta \le 4 \RePart \langle v, B L^{-1} C v \rangle.
\]
Expanding $L^{-1} = (1 + 4\delta)^{-1}\sum_{m=0}^\infty \bigl((1+4\delta)^{-1} D\bigr)^m$ gives $\delta \le \|B C\| / (4\delta)$, because $\|B D^m C\| \le \|B C\|$ for every $m \ge 0$: in each term of $D^m$, the $\mathcal{H}_3$-unitaries commute past $B$ to the left and the $\mathcal{H}_2$-unitaries commute past $C$ to the right, leaving norms unchanged.

For any operators $U$ on $\mathcal{H}_1 \otimes \mathcal{H}_2$ and $V$ on $\mathcal{H}_1 \otimes \mathcal{H}_3$, we have
\[
 \|U V\|^2 \le \|\Tr_1(U^\dagger U)\|\,\|\Tr_1(V V^\dagger)\|.
\]
Indeed, in an orthonormal basis of $\mathcal{H}_1$, for unit vectors $\phi, \psi$ we have
\[
 \langle \phi, U V \psi \rangle
 = \sum_{i,j,k} \langle \phi_i, U_{ij} V_{jk} \psi_k \rangle
 = \sum_{i,j,k} \langle V_{jk}^\dagger \phi_i, U_{ij} \psi_k \rangle,
\]
since $U_{ij}$ and $V_{jk}$ act on disjoint factors $\mathcal{H}_2$ and $\mathcal{H}_3$. Applying Cauchy--Schwarz gives
\[
 |\langle \phi, U V \psi \rangle|^2
 \le \left(\sum_{i,j,k}\|V_{jk}^\dagger \phi_i\|^2\right)
     \left(\sum_{i,j,k}\|U_{ij} \psi_k\|^2\right),
\]
yielding the partial-trace norm bound. Applying this to $U = B$ and $V = C$ and expanding $\Tr_1(B^\dagger B) = \E_{j,k} \Tr(A_j A_k)\, B_j B_k$ (and similarly for $C$) bounds both partial-trace norms by $\E_{j,k}|\Tr(A_j A_k)|$, since the remaining unitary products have norm $1$. Hence $4\delta^2 \le \E_{j,k}|\Tr(A_j A_k)|$, proving~\eqref{eq:tripartite}.
\end{proof}

\subsection{A finite random Clifford basis}\label{sec:clifford-basis}

For an $m$-bit record $w \in \{0,1\}^m$, the encoding uses $d = m + 8\lambda$ qubits. The issuer draws a uniform $d$-qubit Clifford unitary $U$ modulo global phase and sends
\[
 U\bigl(|w\rangle\langle w| \otimes I / 2^{d - m}\bigr) U^\dagger,
\]
retaining the classical description of $U$ for later release. Inverting $U$ and measuring the first $m$ qubits in the computational basis recovers $w$ exactly; the maximally mixed suffix is prepared by sampling $8\lambda$ independent uniform computational-basis bits.

Explicitly, unsigned Hermitian $d$-qubit Paulis are indexed by $(a, b) \in \{0,1\}^d \times \{0,1\}^d$ via $i^{a \cdot b} X^a Z^b$ (integer dot product in the exponent), with commutation sign $(-1)^{a \cdot b' + a' \cdot b}$ from $Z X = -X Z$, nondegenerate symplectic form, and vanishing trace inner products for distinct unsigned Paulis. A Clifford modulo global phase is specified bijectively by the images of the ordered generators $X_1, Z_1, \dots, X_d, Z_d$ forming a symplectic basis with independent signs: every such specification is realized by a polynomial-size circuit of Hadamard, phase $\diag(1, i)$, CNOT, swap, and Pauli gates (reduce the first nonzero image to $Z_1$, rotate its anticommuting partner to $X_1$ and clear off-qubit components with CNOTs controlled by qubit $1$, fix signs with Paulis on qubit $1$, and induct on the remaining $d - 1$ qubits; two circuits with the same generator images differ by a scalar). Sampling proceeds by drawing the first vector uniformly nonzero, the second uniformly on the nonempty affine hyperplane of symplectic pairing $1$, and recursing on their symplectic orthogonal complement by Gaussian elimination. Counts at each step depend only on remaining dimension, so the Clifford is uniform in the uncapped experiment. The implementation caps at most $d$ nonzero draws; the description takes $k_U = 4 d^2 + 2 d$ bits.

\begin{lemma}[Full-record binary and word monogamy]\label{lem:clifford-monogamy}
\leavevmode
\begin{enumerate}
\item For \emph{any two} $m$-bit records $w_0, w_1 \in \{0,1\}^m$, if a splitter receives the random Clifford encryption of $w_b$ for a fair bit $b \in \{0,1\}$ and two separated sites are subsequently given the description of $U$, the probability that both sites output $b$ is at most
\begin{equation}\label{eq:clifford-bit}
 \frac{1}{2} + \varepsilon_C, \qquad
 \varepsilon_C = \frac{1}{2}\sqrt{\frac{D_C}{D_C^2 - 1}}, \qquad
 D_C = 2^{8\lambda + 1},
\end{equation}
even with arbitrary independent shared entanglement.
\item Suppose $w$ is a function of a uniform $h$-bit word $x$ and independent auxiliary coins, with all external context independent of $x$. Even if both sites are also given a fixed binary linear hash of $x$ of at most $\lambda$ bits, the probability that both sites simultaneously output $x$ is at most
\begin{equation}\label{eq:clifford-word}
 \mu = 2\varepsilon_C + 2^{1 + \lambda - h}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), if $w_0 = w_1$ the bound is trivial. Otherwise, fix an invertible binary affine map on the first $m$ bits sending $(w_0, w_1) \mapsto (0^{m-1}0, 0^{m-1}1)$; realized by swaps, bit flips, and CNOTs, this is a Clifford unitary whose right multiplication preserves the uniform Clifford law. Factor the new uniform Clifford as $V (I \otimes W)$ where $V$ is uniform on all $d$ qubits and $W$ is independent uniform on the last $8\lambda + 1$ qubits. Revealing $V$ in advance absorbs it together with the fixed $|0^{m-1}\rangle$ prefix into the splitting channel, leaving an $(8\lambda+1)$-qubit binary instance with maximally mixed $8\lambda$-qubit suffix. Preparing a maximally entangled state $\sum_{j=0}^{D_C-1} |j, j\rangle / \sqrt{D_C}$ of dimension $D_C$, sending the second half through the splitting channel, and measuring the first half with the transpose of $W(Z \otimes I)W^\dagger$ selects each bit with probability $1/2$ and prepares the normalized eigenspace on the input half. By transitivity of symplectic basis construction, the observables are uniform (up to sign) over all $D_C^2 - 1$ nonidentity Paulis, whose mean absolute trace overlap is $D_C / (D_C^2 - 1)$. Lemma~\ref{lem:tripartite} yields~\eqref{eq:clifford-bit}.

For (2), condition on the linear hash of $x$ (which may even be disclosed before separation) and on all independent auxiliary coins determining $x \mapsto w(x)$. By linear elimination, $x$ is uniform on a fiber of size $F \ge 2^{h - \lambda}$. Sample two independent uniform words $(x^{(0)}, x^{(1)})$ in the fiber, run the alleged recovery strategy on the Clifford encryption of $x^{(b)}$ with no decoy information, and only at the final decision give both sites $(x^{(0)}, x^{(1)})$: each site outputs $0$ if its guess equals $x^{(0)}$ and $1$ otherwise. When $b = 0$, both sites succeed with the word-recovery probability; when $b = 1$, $x^{(0)}$ is independent of the entire experiment, so both sites avoid guessing $x^{(0)}$ with probability at least $1 - 2/F$. Averaging over $b$ and applying~\eqref{eq:clifford-bit} yields~\eqref{eq:clifford-word}.
\end{proof}

\subsection{Releasing a different basis per record with fixed-size setup}\label{sec:headers}

Setup samples independent uniform vectors $s_{l,0}, s_{l,1} \in \Z_{Q_0}^{n_0}$ and independent fair selector bits $\sigma_l \in \{0,1\}$ for $1 \le l \le k_U$. The release string consists of $(\sigma_l, s_{l, \sigma_l})_{l=1}^{k_U}$. A header for a basis description $v \in \{0,1\}^{k_U}$ encrypts each bit $v_l$ under both slots $b \in \{0,1\}$ as
\[
 \bigl(a,\; a^t s_{l,b} + (Q_0/2) v_l + e \bmod Q_0\bigr),
\]
using fresh uniform $a \in \Z_{Q_0}^{n_0}$ and independent implemented errors $e$ of width $n_0$. Subtraction and rounding using the released vector $s_{l,\sigma_l}$ recovers $v_l$ with zero error because $|e| \le n_0^2 < Q_0/4$.

\begin{lemma}[Delayed basis release for one target header]\label{lem:header-switch}
Fix one target issuance position among $q$ issuances. In the target header alone, replace each bit encrypted in the unselected slot $1 - \sigma_l$ by its complement $1 - v_l$. For any efficient experiment with all other headers honest (including post-separation release), the acceptance probability changes by at most
\begin{equation}\label{eq:beta-R}
 \beta_R = 2 k_U \bigl(\Delta_{n_0} + q\,2^{-2 n_0}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
The unreleased slot is the one we can change. For $l = 1, \dots, k_U$ in turn, we change coordinate $l$ by embedding a Decision-LWE sample under the unreleased secret $s_{l, 1-\sigma_l}$ into slot $1 - \sigma_l$ of \emph{all} $q$ headers, adding the appropriate message shifts; that vector is never released or used elsewhere. Replacing the $q$ implemented errors by ideal $D_{n_0}$ errors costs at most $q 2^{-2 n_0}$ on each side. In the uniform-row hybrid, flipping the target bit in slot $1 - \sigma_l$ has zero effect. Reversing the steps and summing over $k_U$ coordinates proves~\eqref{eq:beta-R}. The reduction may perform arbitrary efficient postprocessing knowing all originally sampled basis descriptions, provided the unreleased vectors appear nowhere outside the headers.
\end{proof}

In the modified distribution produced by Lemma~\ref{lem:header-switch}, we can first sample the target header encrypting a fresh fair bit $a'_l$ in slot $0$ and $1 - a'_l$ in slot $1$ before separation, and only at post-separation release set $\sigma_l = a'_l \oplus v_l$. Conditioned on $v$, the selectors $\sigma_l$ remain independent fair bits and the joint law is identical to the modified header law, while all other headers require neither $\sigma_l$ nor the target basis $v$. Thus the modified experiment satisfies the exact independence hypothesis of Lemma~\ref{lem:clifford-monogamy}(2), with no need to reveal any pseudorandom seed generating all bases.

\section{The Secret-Key Single-Decryptor Encryption Scheme}\label{sec:scheme}

The number of table systems depends only on the security parameter. For $L = \lceil\log_2 \lambda\rceil$ and $K = 2^L$, setup creates $L$ groups of $K$ independent hidden-instruction table systems from Section~\ref{sec:tables}, for $L K$ systems in total. An ABE attribute is the concatenation of inputs to all $L K$ systems. A record's combined branching program $P$ outputs $0$ (authorized) if \emph{every} one of the $L K$ systems enables and $1$ otherwise, implemented by a running conjunction within the register bounds of Section~\ref{sec:table-comp}. We use ABE dimension
\[
 n = \up(\max(1024, \lambda, L K a_0, L K T_0))
\]
and message length $\ell = \lambda$.

Here $m$ denotes record length, not the local ABE column count. A classical decryption record consists of the hidden word $x \in \{0,1\}^h$, the ordered encrypted bit pairs of all $L K$ tables (each pair occupies $(n_0 + 1)\log_2 Q_0$ bits), and the $\lambda$ short ABE key vectors $z_1, \dots, z_\lambda \in \Z^{10w}$ stored modulo $Q$ (mapped to unique centered representatives during decryption; the program graph is deterministically determined by the tables and parameter). Thus the record length is
\[
 m = h + L K H J B f M_0 (n_0 + 1)\log_2 Q_0 + \lambda (10w)\log_2 Q,
\]
which fixes $d = m + 8\lambda$ and $k_U = 4 d^2 + 2 d$ in Section~\ref{sec:clifford} completely independently of the number of issued keys $q$. The serial $s$ sits outside the encrypted record. Table evaluation needs neither the label masters nor the mask polynomials.

\begin{itemize}
\item \textbf{Setup($1^\lambda$):} Generate the $L K$ independent label masters (Section~\ref{sec:tables}), the ABE setup (Section~\ref{sec:abe}), and the header setup (Section~\ref{sec:headers}). Set $\ek$ to consist of the ABE public parameters and the header release string, and store the ABE public parameters, trapdoors and masters in $\msk$.
\item \textbf{Issue($\msk$):} Draw fresh independent uniform $s, x \in \{0,1\}^h$. Generate fresh tables for $(s, x)$ under all $L K$ shared masters (using fresh mask polynomials, permutation randomizers, digit lifts, and bit encryptions), and generate the ABE key for the combined conjunction program. Sample a fresh $d$-qubit Clifford basis $U$ as in Section~\ref{sec:clifford-basis}, encrypt the resulting $m$-bit classical record in basis $U$ with an $8\lambda$-qubit maximally mixed suffix, and form its header under the header master. Output $(s, \text{header}, \text{encrypted quantum register})$.
\item \textbf{Encrypt($\ek, m'$):} Sample independent public inputs $U$ for all $L K$ systems (requiring no secret label master), and output the header release string, the ABE public parameters, and the ABE encryption of $m' \in \{0,1\}^\lambda$ under the concatenated attribute. All ciphertext components are classical.
\item \textbf{Decrypt($\text{key}, \text{ct}$):} Recover the Clifford description $U$ from the header using the ciphertext's release string, apply $U^\dagger$, coherently copy the $m$-bit classical record, re-apply $U$ to restore the quantum register, and run classical ABE decryption on the copied record.
\end{itemize}

\emph{Restoration} is exact for each fixed honest record and correct release string. After $U^\dagger$ the record is fixed, independently of the mixed suffix, so copying it and reapplying $U$ restores the issued state even if the classical answer is wrong. \emph{Correctness} is averaged over honest setup, issuance and fresh encryption coins. By Sections~\ref{sec:abe} and~\ref{sec:tables}, the error is at most $L K\,2^{-H}+\alpha$ with $q=1$ in Section~\ref{sec:accounting}. The authorized rounding bound holds for all messages simultaneously at fixed coins. A union bound gives polynomial honest reuse, not robustness to malformed inputs. All sizes are polynomial in $\lambda$ (Section~\ref{sec:costs}).

\section{What \texorpdfstring{T\kern.01em wo}{Two} Samples Prove About an Entangled Program}\label{sec:two-samples}

We need to compare two tests on one program, not on two copies of it. Fix a site, retain all other sites, environments and classical records as a reference system, and let $\psi$ purify the joint state. For vectors $v$ that may depend on classical randomness (modeled as orthogonal direct-sum branches), write $\|v\|_2 = (\E\langle v, v \rangle)^{1/2}$. An \emph{ordinary preparation} $w$ is a polynomial-time, possibly subnormalized vector produced from this experiment using the released key $\ek$ and ordinary tests (a success projection on work registers can define a subnormalized branch), without calling any private instruction sampler $V_p$. We apply the estimates below solely to the single ordinary preparation constructed in Section~\ref{sec:recovery}. Throughout these vector estimates, discard branches in which two issued serials collide; this has probability at most $\binom{q}{2} 2^{-h}$ and depends only on the public serials.

\subsection{Mean effects and efficient comparisons}\label{sec:mean-effects}

For a classical tested sample $z$ (including the correct answer), let $E_z$ be the compressed yes-projection for program success, and let $E$ be its average over ordinary encryption samples. For any two samples $z, z'$, the real overlap $\RePart\langle w, E_z E_{z'} w \rangle$ is an efficiently testable signed statistic: implement $E_z$ as a zero-work block (compute success, copy its flag, uncompute, select flag $1$ and zero work), compose the two blocks on fresh work, apply the product controlled on a $|+\rangle$ qubit, and measure that control in the sign basis (outputting a fair sign if the subnormalized preparation $w$ fails). Thus a probability comparison of cost $d$ shifts this real overlap by at most $2d$. Replacing one factor by $E_z - b I$ costs at most $4d$: flip a fair coin to choose between $E_z$ and $-b I$ (realizing $b$ via fair coins) and double the statistic. This uses only a single copy of the program state. Superpositions over classical coins retain an orthogonal coin record so the compressed block implements their exact average; fixed classical circuit descriptions can be interpreted reversibly with polynomial overhead.

For a nonempty subset $S \subseteq [L]$, independently draw one uniform system index in $[K]$ for each group $g \in [L]$. In groups belonging to $S$, replace the public input $U$ of that selected system by a fresh private sample from $V_p$; all other systems use $U$. The ciphertext is otherwise an honest test encryption. Let $E_{S,p}$ be the resulting mean success effect (averaged also over the system indices), with $E_{\varnothing,p} = E$. Define the Hermitian operator
\[
 H_p = \sum_{\varnothing \neq S \subseteq [L]} (-1)^{|S| + 1} E_{S,p}.
\]
Its operator norm is at most $K - 1$ and its coefficients sum to $1$; this is a signed operator combination in the security reduction, never a physical distribution used by the scheme. The three bounds below hold for every ordinary preparation $w$ with $\|w\|_2 \le 1$.

\begin{lemma}[Ordinary-to-enabled, instruction-change, and disabled-endpoint bounds]\label{lem:three-ops}
For every ordinary preparation $w$ with $\|w\|_2 \le 1$:
\begin{enumerate}
\item \emph{(Ordinary to enabled.)} If instruction $p$ enables every issued record,
\begin{equation}\label{eq:e0}
 \|(E - H_p) w\|_2 \le e_0 := K \sqrt{K^{-L} + 2 d_1}.
\end{equation}
\item \emph{(Instruction change.)} If instructions $p, p'$ agree on every issued record,
\begin{equation}\label{eq:e1}
 \|(H_p - H_{p'}) w\|_2 \le e_1 := K \sqrt{8 L d_2}.
\end{equation}
\item \emph{(Disabled endpoint.)} If instruction $p$ disables every issued record,
\begin{equation}\label{eq:e2}
 \|(H_p - b I) w\|_2 \le e_2 := 2 K \sqrt{\beta + q\,2^{-H}}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Proof of~\eqref{eq:e0}.} Cancellation depends on where the two index lists first differ. Write $E - H_p = \sum_{S \subseteq [L]} (-1)^{|S|} E_{S,p}$ and expand $\|(E - H_p) w\|_2^2$ over all pairs $(S, S')$. We may draw the two independent length-$L$ index lists before expanding. If the two lists coincide in all $L$ groups (probability $K^{-L}$), bound each of the $K^2$ signed overlaps by $1$. Otherwise, fix the first group where the two lists differ. For each $S'$ and each $S$ excluding that group, pair $(S, S')$ with $(S \cup \{g\}, S')$: the two terms carry opposite signs, differ only by toggling a single private sample vs.\ a public input $U$ in that particular system, and the second sample uses $U$ in that system even if group $g \in S'$. Because all other label masters are independent, Lemma~\ref{lem:table-privacy}(1) applies, costing at most $2 d_1$ per paired real overlap. Summing over at most $K^2/2$ pairs (or bounding all $K^2$ terms conservatively) yields $\|(E - H_p)w\|_2^2 \le K^2(K^{-L} + 2 d_1)$, proving~\eqref{eq:e0}. With $L$ groups of $K$ slots, a diagonal term survives only if every group matches. One polynomial-size group would leave inverse-polynomial weight.

\emph{Proof of~\eqref{eq:e1}.} Here both samples can be private. Expanding $\|(H_p - H_{p'}) w\|_2^2$ gives four operator terms $(H_p, H_p)$, $(H_p, H_{p'})$, $(H_{p'}, H_p)$, and $(H_{p'}, H_{p'})$. In each term, switch every occurrence of $p'$ to $p$ one system at a time so that the four signed sums cancel identically. For any pair of nonempty subsets $(S, S')$, the $(H_p, H_p)$ term needs $0$ switches, each cross term switches at most $L$ systems, and the $(H_{p'}, H_{p'})$ term switches at most $2L$ systems. At each switched system at most two private samples are present (a missing sample may be generated and discarded for the two-sample comparison of Lemma~\ref{lem:table-privacy}(2)). Charging $2 d_2$ per switched system per real overlap across at most $K^2$ subset pairs gives $2 d_2 K^2 (0 + L + L + 2L) = 8 K^2 L d_2$, proving~\eqref{eq:e1}.

In both~\eqref{eq:e0} and~\eqref{eq:e1}, the comparison simulator generates the serial/word list, obtains the affected tables and the one or two private inputs, and generates all remaining independent systems, ABE keys, Clifford headers, quantum records, and adversarial/ordinary operations itself (preparing tables before running the splitter and withholding the test samples). Instructions depend only on the list and fresh coins, and no third private sample of the affected system is ever drawn. The bounds control averaged squared norms rather than pointwise values conditioned on rare transcripts.

\emph{Proof of~\eqref{eq:e2}.} At the disabled endpoint only one of the two ciphertexts has to hide its message. Write $H_p - b I = \sum_{S \neq \varnothing} (-1)^{|S|+1}(E_{S,p} - b I)$. In each term of the expanded square, replace the encrypted message of the first sample by $0^\lambda$. Preselect both activation patterns, attributes, and tables before ABE setup. Focusing on the first activated system of the first sample, a union bound over all $q$ records shows that some program authorizes the first attribute with probability at most $q\,2^{-H}$ (an unconditional bad-event charge). Otherwise every $P_i$ rejects the first attribute, so Lemma~\ref{lem:abe-hiding} applies: the simulator produces the second sample and all ordinary tests via public ABE encryption and generates all other setup data, allowing the challenge message pair to be chosen after separation. Because the second factor is centered ($E_{S',p} - b I$), the scalar part of the first factor cancels under the change, so each real overlap shifts by at most $4(\beta + q\,2^{-H})$. Once the first ciphertext encrypts $0^\lambda$, the tested answer is independent of both the ciphertext and the program, making its mean success effect identically $b I$ (for both bit guessing and uniform search), so every term vanishes. Summing over at most $K^2$ subset pairs gives~\eqref{eq:e2}. (When $q = 0$, applying Lemma~\ref{lem:abe-hiding} directly to the ordinary experiment with no keys gives $\|(E - b I)w\|_2 \le 2\sqrt{\beta}$.)
\end{proof}

\subsection{A Fourier coefficient for each serial}\label{sec:fourier}

Order the distinct issued serials $s_1 < \dots < s_q$, with corresponding hidden words $x_1, \dots, x_q$. Let $p_0$ be the all-enabled instruction $(0^h, 0^h, 0)$ and let $p_j = p_{s_j, 0^h, 1}$ for $1 \le j \le q$ (which enables precisely records with serial $> s_j$; thus $p_q$ disables all $q$ records). For independent uniform $r \in \{0,1\}^h$ and $c \in \{0,1\}$, define the Hermitian operator
\[
 A_j = 2\,\E_{r,c}\bigl[(-1)^{c + \langle r, x_j \rangle} H_{p_{s_j, r, c}}\bigr].
\]
On the issued list, $p_{s_j, r, c}$ agrees with $p_{j-1}$ whenever $c + \langle r, x_j \rangle \equiv 0 \pmod 2$ (positive sign) and agrees with $p_j$ whenever $c + \langle r, x_j \rangle \equiv 1 \pmod 2$ (negative sign), with both signs equally likely due to $c$. By~\eqref{eq:e1}, the triangle inequality, and Cauchy--Schwarz over $(r, c)$, we have $\|(A_j - H_{p_{j-1}} + H_{p_j}) w\|_2 \le 2 e_1$. Telescoping across $j = 1, \dots, q$ \emph{on the same ordinary vector $w$} and combining with~\eqref{eq:e0} and~\eqref{eq:e2} yields
\begin{equation}\label{eq:telescope}
 \left\|\left(E - b I - \sum_{j=1}^q A_j\right) w\right\|_2
 \le e_* := e_0 + 2 q e_1 + e_2.
\end{equation}
All operators here act locally on the fixed site (with classical controls). Although expressing $A_j$ refers to $x_j$, Section~\ref{sec:recovery} prepares a coherent superposition over all candidate words without knowing $x_j$.

\section{\texorpdfstring{F\kern.01em rom}{From} Telescoping to Simultaneous Word Recovery}\label{sec:recovery}

The telescope bounds a sum of local operators. To recover words at all sites we must amplify a single attempt without a fresh program. The processors receive the label masters, the public serial list, and the header release string, but are never given the secret words $x_j$, tables, or decryption records separately. This is allowed because Lemma~\ref{lem:clifford-monogamy}(2) tolerates arbitrary auxiliary data independent of the target word.

\subsection{\texorpdfstring{T\kern.01em wo}{Two} projections and a coherent spectral filter}\label{sec:filter}

Given a binary test with compressed effect $X = \Pi Q \Pi$, where $\Pi$ projects onto zero work and $Q$ here denotes a pulled-back yes-projection, not the modulus, Jordan's decomposition splits $\mathcal{H}$ into orthogonal two-dimensional invariant planes (and one-dimensional endpoint lines): for each unit eigenvector $v \in \ran(\Pi)$ of $\Pi Q \Pi$ with eigenvalue $0 < x < 1$, let $u = (Q v - x v)/\sqrt{x(1-x)}$. Then $\{v, u\}$ is orthonormal by $Q^2 = Q$, different eigenvectors yield orthogonal planes via $\langle Q v, Q v' \rangle = \langle v, Q v' \rangle$, and in the basis $\{v, u\}$,
\[
 \Pi = \diag(1, 0), \qquad
 Q = \begin{pmatrix} x & \sqrt{x(1-x)} \\ \sqrt{x(1-x)} & 1 - x \end{pmatrix}.
\]
Starting in outcome $1$ of $\Pi$, record $m_f$ alternating outcomes of $Q, \Pi, Q, \dots$ coherently on fresh ancilla bits. On the eigenvalue-$x$ plane, the $m_f$ indicators of agreement with the preceding outcome are independent $\mathrm{Bernoulli}(x)$ variables regardless of the previous outcome. For any dyadic function $f \colon \{0, 1/m_f, \dots, 1\} \to [0,1]$ of their empirical mean $Y$, computing a flag with probability $f(Y)$ using retained uniform coins, uncomputing, and projecting onto flag $1$ and zero work implements a compressed block whose \emph{amplitude} on the original space is diagonal with eigenvalues $\E_x[f(Y)]$ (off-diagonal terms vanish by orthogonality of planes).

Fix a dyadic gap $0 < g \le 1 - b$, set $\delta = g/2$, and fix a dyadic tolerance $0 < \tau < 1/4$. Put
\begin{align*}
 m_f &= \left\lceil\frac{4}{\delta^2 \tau^2}\right\rceil, \qquad
 f(y) = \ind[y \ge b + \delta], \qquad
 p = \left\lceil\log_2\frac{4}{\delta\tau}\right\rceil, \\
 d(y) &= \begin{cases}
   0, & f(y) = 0, \\
   \lfloor 2^p \delta / (y - b) \rfloor 2^{-p}, & f(y) = 1.
 \end{cases}
\end{align*}
Let $F(E)$ and $G(E)$ be the corresponding amplitude operators. For $x \ge b + g$, Chebyshev's inequality gives $1 - F(x) = \Pr_x[Y < b + \delta] \le \mathrm{Var}_x(Y)/\delta^2 \le 1/(4 m_f \delta^2) \le \tau^2$. Moreover, for every $x \in [0,1]$,
\[
 |(x - b) G(x) - \delta F(x)| \le \E_x|x - Y| + 2^{-p}
 \le \frac{1}{2\sqrt{m_f}} + 2^{-p} \le \delta \tau.
\]
Setting $v = F(E)\psi$ and $w = G(E)\psi$, both are ordinary preparations defined on the original program state; applying~\eqref{eq:telescope} to $w$ gives
\[
 \left\|\delta v - \sum_{j=1}^q A_j w\right\|_2 \le \delta\tau + e_*.
\]
Only $v$ is executed by the actual recovery circuit; $w$ serves purely as an analysis vector implementable by the comparison simulators.

\subsection{The ideal successful block}\label{sec:ideal-block}

Assume $q \ge 1$ and set $R = \up(q)$. Prepare a uniform coherent superposition over $j \in [R]$ (failing on padding indices $j > q$) together with uniform $(r, c) \in \{0,1\}^h \times \{0,1\}$. Controlled on $(j, r, c)$, implement $H_{p_{s_j, r, c}}/K$ as a compressed block using a uniform superposition over all $K = 2^L$ subsets $S \subseteq [L]$ with sign $(-1)^{|S|+1}$ (giving zero success amplitude on $S = \varnothing$), averaging over system indices, private inputs, encryption coins, and program tests by uncomputing the selection Hadamards onto zero. Retaining $(j, r, c)$, apply phase $(-1)^c$, project $c$ back onto $|+\rangle$, and apply the $h$-qubit Hadamard transform to $r$. The resulting block for output $(j, z)$ is identically
\[
 \frac{1}{K\sqrt{R}}\,\E_{r,c}\bigl[(-1)^{c + \langle r, z \rangle} H_{p_{s_j, r, c}}\bigr].
\]
All compressed conditions are checked jointly in a single final success projection; the unitary $V$ preceding that projection does not use any $x_j$. In the \emph{ideal} experiment, additionally require $z = x_j$ in the success projection. The resulting ideal success operator $M$ (on zero work) and its effect $A = M^\dagger M$ are
\begin{equation}\label{eq:ideal-M-A}
 M = \frac{1}{2 K \sqrt{R}}\sum_{j=1}^q |j, x_j\rangle A_j, \qquad
 A = M^\dagger M = \frac{1}{4 K^2 R}\sum_{j=1}^q A_j^2.
\end{equation}
Here $A$ denotes a recovery effect, not the ABE matrix. Every accepting outcome of this ideal block outputs an exact valid pair $(j, x_j)$, requiring no quality judgment about any post-measurement residual decryptor.

\subsection{Retry amplification without a fresh state}\label{sec:retry}

The accepting branch of $F(E)$ has subnormalized vector $v$, so its squared norm already includes the probability of passing the filter. With zero ancilla for $V$, the procedure measures $Q = V^\dagger P_{\mathrm{success}} V$. On yes, it applies $V$ and reads $(j, z)$. On no, it measures $\Pi$ (zero work) and retries the $Q$ test on \emph{either} outcome. It reports failure after $T_r$ consecutive negative tests.

In the ideal experiment, any yes outcome produces a correct word. On a Jordan plane of Section~\ref{sec:filter} with eigenvalue $a \in [0,1]$ of $A$, the first no occurs with probability $1 - a$, and each subsequent no-then-$\Pi$-then-no transition (summing over both outcomes of $\Pi$) has probability $a^2 + (1 - a)^2 = 1 - 2a(1 - a)$. By orthogonality of planes, the total failure effect after $T_r$ retries is
\[
 n_{T_r}(A), \qquad
 n_{T_r}(a) = (1 - a)\bigl(1 - 2a(1-a)\bigr)^{T_r - 1}, \qquad
 a\,n_{T_r}(a) \le \frac{1}{2 T_r},
\]
where the last inequality follows from $1 \ge \sum_{i=0}^{T_r-1} u(1-u)^i \ge T_r u(1-u)^{T_r-1}$ at $u = 2a(1-a)$ (and holds trivially at $a \in \{0,1\}$).

Put $P = n_{T_r}(A)^{1/2}$ and $S=\sum_j A_j$. Because each $A_j$ is Hermitian, Cauchy--Schwarz gives $(\sum_{j=1}^q A_j)^2 \preceq q \sum_{j=1}^q A_j^2$ (evaluated on any vector $u$, $\|\sum_j A_j u\|^2 \le q \sum_j \|A_j u\|^2$, requiring no pairwise commutation). Together with~\eqref{eq:ideal-M-A},
\[
 \|P S\|^2 = \|P S^2 P\|
 \le 4 K^2 R q\,\|P A P\|
 \le \frac{2 K^2 R q}{T_r}.
\]
Applying $P$ to $\delta v = \sum_j A_j w + (\delta v - \sum_j A_j w)$ and using $\|w\|_2 \le 1$, $\|P\| \le 1$, and the bound of Section~\ref{sec:filter} yields
\begin{equation}\label{eq:retry-bound}
 \|P v\|_2 \le 2\tau + \frac{e_*}{\delta}, \qquad
 T_r = \left\lceil\frac{2 K^2 R q}{\delta^2 \tau^2}\right\rceil.
\end{equation}
A failed attempt may disturb the program. We used~\eqref{eq:telescope} only on the ordinary preparation before the first attempt. The operator bound on $n_{T_r}(A)$ accounts for every later attempt, including the branch on which the work register fails to reset.

We now run the local procedures at all $N = q + 1$ sites. The probability that all $N$ sites pass their $F(E_i)$ filters on non-colliding serials is at least $p_g - 2 N \tau^2 - \binom{q}{2} 2^{-h}$ (diagonalizing $E_1, \dots, E_N$ on their tensor factors and using $(1 - \tau^2)^{2N} \ge 1 - 2N\tau^2$). By~\eqref{eq:retry-bound}, the unconditional probability that site $i$ passes its filter and fails all $T_r$ ideal retries is at most $(2\tau + e_*/\delta)^2$; trace-preserving local operations on other sites do not alter this marginal, so a union bound over all $N$ sites is valid without conditioning on other sites' outcomes. (For $q = 0$, applying $w$ from Section~\ref{sec:filter} with $\|(E - b I)w\|_2 \le 2\sqrt{\beta}$ directly yields $p_g \le 2\tau^2 + (\tau + 2\sqrt{\beta}/\delta)^2$.)

\section{Removing the Word Oracle and Concluding Security}\label{sec:conclude}

The ideal procedure recognizes a correct word, but real processors cannot test it directly. After the splitter and local programs are fixed, we draw independent uniform binary matrices $D_j \in \{0,1\}^{\lambda \times h}$ and supply the processors with $(D_j, D_j x_j)$ for all $j \in [q]$. We replace the ideal exact test $z = x_j$ in Section~\ref{sec:ideal-block} by the efficient hash check $D_j z = D_j x_j$. For any fixed $z \neq x_j$, $\Pr[D_j z = D_j x_j] = 2^{-\lambda}$ since each independent row of $D_j$ has a uniform bit on any nonzero difference.

For the coherent comparison across $N$ sites and $T_r$ retries, we purify all intermediate measurement records and pad stopped branches by identity gates. Before each predicate query in the ideal run, the state is completely independent of $\{D_j\}$. Only the component on which the predicates disagree contributes to the difference of the two controlled flips. Its norm bounds each contribution, so twice that norm bounds the difference. Summing basis weights, even in superposition over $j$, bounds its expected squared norm by $2^{-\lambda}$. Implementing each pulled-back measurement $Q$ via $V$, a controlled outcome flip, and $V^\dagger$ uses at most two predicate calls per test (the final $V$ upon success uses none). Telescoping unitaries with an ideal prefix and a hash-modified suffix (whose unitary suffix preserves norm), applying Cauchy--Schwarz over $\{D_j\}$, and using $|\langle u, \Pi' u \rangle - \langle u', \Pi' u' \rangle| \le 2\|u - u'\|$ for unit vectors and effects bounds the total shift of any final event probability---including checking afterward whether every site output a genuine $(j, x_j)$---by $8 N T_r 2^{-\lambda/2}$. Letting $P_{\mathrm{rec}}$ denote the probability that all $N$ sites recover genuine issued pairs in this efficient hash experiment,
\begin{equation}\label{eq:Prec}
 P_{\mathrm{rec}} \ge p_g - \binom{q}{2} 2^{-h} - 2 N \tau^2
   - N\!\left(2\tau + \frac{e_*}{\delta}\right)^{\!2}
   - 8 N T_r 2^{-\lambda/2}.
\end{equation}
The hash matrices and digests belong solely to the reduction; neither issuance nor encryption contains them.

Whenever all $N = q + 1$ sites output genuine pairs among $q$ issuances, by the pigeonhole principle some pair of distinct sites outputs the same issuance's word. Fix a pair of sites and an issuance position (prior to sorting by serials, using the public serial list for translation). Apply Lemma~\ref{lem:header-switch} to switch only that target issuance's header, at cost $\beta_R$; the experiment is efficient, including checking the final recovered words against the known words. In the modified distribution, simulate the target header before separation and define the release selectors $\sigma_l$ afterward from the target basis $U$. Conditioned on the label masters, serials, all other records, all other hashes, and the independent coins generating the target record, the entire target classical record is a fixed function of the uniform target word $x$, and no information given to the splitter depends on $x$ except its Clifford encryption. Both sites receive at most the $\lambda$-bit linear hash $D_j x$ (plus data independent of $x$), and all other sites may be traced out since there is no post-separation communication. By Lemma~\ref{lem:clifford-monogamy}(2), the two sites jointly recover $x$ with probability at most $\mu$. (Notice that neither the target ABE program nor its tables are given separately here; Section~\ref{sec:two-samples} gave them to a separate simulator.)

Applying a union bound over all $q \binom{N}{2}$ triples of (target issuance, pair of sites) and combining with~\eqref{eq:Prec} yields the main security inequality (with finite-sampling accounting detailed in Section~\ref{sec:accounting}):
\begin{equation}\label{eq:main-security}
 \boxed{\displaystyle
 p_g \;\le\; \binom{q}{2} 2^{-h} + 2 N \tau^2
   + N\!\left(2\tau + \frac{e_*}{\delta}\right)^{\!2}
   + 8 N T_r 2^{-\lambda/2}
   + q \binom{N}{2}(\mu + \beta_R) + \mathcal{E}_{\mathrm{fin}}.}
\end{equation}

\section{Error Accounting and Quantifiers}\label{sec:accounting}

Only the rejection caps remain to be charged in~\eqref{eq:main-security}; Gaussian approximation errors are already built into~\eqref{eq:abe-beta}, \eqref{eq:d1-d2}, and~\eqref{eq:beta-R}. All non-dyadic uniform draws in the scheme occur during setup and issuance. In both the real game and any single comparison simulator, the total number of such draws is bounded by
\[
 Z = 100(q+1) L K H J B f\bigl((3h+1)f + (L_0+1)(W+1)(b_0+1) + d + 1\bigr),
 \qquad \alpha = Z\,2^{-8\lambda}.
\]
Indeed, each master shuffle uses at most $f$ draws per variable, each cell's transition randomizers use at most $(L_0 + 1) W$ draws, all transition lifts use $f L_0 W$ draws per cell, and each Clifford basis uses at most $d$ nonzero draws. Every conditioned comparison in the proof is executed without conditional sampling by drawing the original independent coins and assigning zero comparison weight on excluded events; the conditional characterizations in Lemma~\ref{lem:table-privacy} are purely distributional arguments. All system indices, subsets, and filter coins have power-of-two ranges, so coherent repetitions of encryption, private sampling, and filters invoke zero capped draws. Coupling ideal draws to the first cap failure shifts any endpoint probability by at most $\alpha$. Propagating this through~\eqref{eq:abe-beta}, \eqref{eq:d1-d2}, \eqref{eq:beta-R}, and~\eqref{eq:e0}--\eqref{eq:Prec} gives the explicit finite-sampling substitutions
\[
 \Delta_{n_0} \longmapsto \Delta_{n_0} + 2\alpha, \qquad
 \Delta_n \longmapsto \Delta_n + 2\alpha, \qquad
 \mathcal{E}_{\mathrm{fin}} = \alpha,
\]
since each decision comparison has two endpoints and the original game shifts by at most $\alpha$. (The average honest error increases by at most $\alpha$ at $q=1$; fixed-record restoration is unchanged; in Lemma~\ref{lem:abe-hiding}, simulators use the implemented Gaussian samplers, and hybrids replacing encrypted bits by uniform pairs may still generate and discard the original lifts. No step postselects on an inverse-exponential event.)

If the splitter chooses $q$ randomly up to its polynomial runtime bound $q_*$, decompose the game by branches of $q \in \{0, \dots, q_*\}$; summing the resulting bounds multiplies the right-hand side of~\eqref{eq:main-security} by at most $q_* + 1$ (using the $q = 0$ bound of Section~\ref{sec:retry} and its cap error). Fixed-branch simulators output a fair sign or fixed default whenever the realized count differs from $q$, incurring zero conditioning loss. This is a cost of the reduction: $q_*$ bounds the request count but never enters an honest algorithm.

For any fixed polynomial-size adversary and fixed inverse-polynomial gap $g$, every primitive error term is negligible in $\lambda$ (noting $K^{-L} = 2^{-L^2} \le 2^{-(\log_2\lambda)^2}$, and any polynomial times a negligible function or its fixed root stays negligible). Suppose toward a contradiction that $p_g \ge \epsilon = \lambda^{-a}$ on infinitely many $\lambda$. Fix a dyadic inverse-polynomial lower bound on $g$ and choose $\tau$ to be a dyadic power of two in $[\epsilon/(200(q_*+1)^2),\, \epsilon/(100(q_*+1)^2))$. For this fixed polynomial choice of $\tau$, the retry count $T_r$ is polynomial in $\lambda$, and for all sufficiently large $\lambda$ we have $e_*/\delta \le \tau$; hence all $\tau^2$-terms even after summing over $0 \le q \le q_*$ total at most $11(q_* + 1)^2 \tau^2 < \epsilon/2$, while all remaining terms are negligible for these fixed polynomial-size reductions, contradicting $p_g \ge \epsilon$. This proves Theorem~\ref{thm:main} without ever taking an infimum over unbounded reduction runtimes.

\section{Prior Work, Scope, and Costs}\label{sec:literature}

\subsection{Technical lineage}\label{sec:lineage}

Three tasks call for different tools: hiding an instruction, protecting the record that acts on it, and turning independent issuances into copies.
\begin{itemize}
\item \emph{Branching programs.} We adapt the bounded-length evaluation of Gorbunov and Vinayagamurthy~\cite{GV15} (Sections~3--5), with $0$ rather than $1$ denoting authorization here. Circuit ABE~\cite{GVW13} and fully key-homomorphic evaluation~\cite{BGGHNSVV14} are antecedents; short-basis sampling~\cite{GPV08} and gadget trapdoors~\cite{MP12} motivate our finite samplers.
\item \emph{Tracing.} Mixed functional encryption~\cite{GKW18}, attribute-based tracing~\cite{CVWWW18}, trace-and-revoke~\cite{KW20} and pairing-based tracing~\cite{Zha25} motivate the hidden instructions. Here the reduction knows the serial list and proves two-sample hiding directly, without a tracing or pairing assumption.
\item \emph{Alternating projections and quantum decoding.} We adapt in-place amplification~\cite{MW05} and projective tests for quantum decoders~\cite{Zha20}. We invoke instruction hiding on a single ordinary preparation, never on a state left by a retry.
\item \emph{Secret-key SDE and monogamy.} For the model see Kitagawa and Nishimaki~\cite{KN23} and \c{C}akan et~al.~\cite{CGKNY26}. Section~\ref{sec:clifford} proves its own full-record bound. Bhattacharyya, Broadbent, and Culf~\cite{BBC26} give the observable-overlap inequality (Appendix~A, Theorem~5) and a Clifford message reduction (Theorem~1). Ananth, Ragavan, and Sahai~\cite{ARS26} and Ragavan~\cite{Rag26} treat one-bit information-theoretic encryption. Our Schur complement allows singular $K=I-D$.
\item \emph{Pure-key conversion.} Section~\ref{sec:copies} adapts the purification method of \c{C}akan et~al.~\cite[\S4]{CGKNY26}, the Goldreich--Goldwasser--Micali tree~\cite{GGM86} and Zhandry's small-range method~\cite{Zha12}. We prove the required bounded-copy comparison directly, without assuming quantum oracle security.
\end{itemize}
No external unrefereed preprint is imported as a black-box assumption anywhere in the proof.

\subsection{Explicit scope boundaries}\label{sec:boundaries}

The restrictions matter even for a single ciphertext or a pair of tests.
\begin{enumerate}
\item \emph{Delayed release of $\ek$ is substantive.} Because an honest ciphertext contains the header release string, exposing even a single honest ciphertext before separation (or publishing the release string at setup) allows a splitter to decode a classical ABE record from one issued quantum state and duplicate it classically. The pure-copy conversion of Section~\ref{sec:copies} does not lift this restriction, since measuring the tag register collapses to a single classical branch. Public-key SDE and security with a pre-separation encryption oracle remain open under plain Decision-LWE without obfuscation. Likewise, honest decryption requires the ciphertext's release string, so the scheme provides no public quantum-money verification procedure.
\item \emph{Raw linear views are never exposed.} In Section~\ref{sec:tables}, the degree-$\lambda$ polynomial shares of an instruction remain strictly private intermediate values behind randomly permuted selectors, fresh LWE keys, and encrypted randomized transition tables. Publishing raw shares would allow immediate interpolation from $\lambda + 1$ rows; our security proof operates solely on the encoded table distributions of Lemma~\ref{lem:table-privacy}.
\item \emph{One sample cannot control an operator square.} Consider a hidden fair sign choosing constant bit $0$ or $1$ versus a fresh fair bit: their single-sample marginals match, yet the averaged squared difference of acceptance effects is $I/4$ rather than $0$. Hence a one-sample hybrid alone cannot establish~\eqref{eq:e1}; our grouping in~\eqref{eq:e0} isolates one sample on off-diagonal index lists while~\eqref{eq:e1} explicitly uses two-sample privacy, where distinct nonces $(1, u), (1, u')$ give full rank-$2$ masking and the $f^{-h}$ collision probability in~\eqref{eq:d1-d2} is essential.
\item \emph{Format-hiding permutations and dithers are essential.} Encoding a permutation on $W$ states as a list of $W$ fixed-length images would distinguish valid paths from uniform strings with probability $1 - W!/W^W$ (already $29/32$ at $W = 4$). The lifted Fisher--Yates digits and half-interval dithers in Section~\ref{sec:table-comp} eliminate this format leak.
\item \emph{Marginal success cannot be multiplied and both reset outcomes must be tracked.} On $(|01\rangle + |10\rangle)/\sqrt{2}$, both marginals pass $|1\rangle$ with probability $1/2$ while joint success is $0$; \eqref{eq:Prec} therefore starts from joint spectral mass and subtracts unconditional local failure probabilities, amplified via $T_r$ retries to avoid exponential $4^{-N}$ loss across $N$ sites. In Section~\ref{sec:retry}, retaining only the reset-to-zero branch would miss the nonzero reset outcome; tracking both gives the exact transition $a^2 + (1 - a)^2$. Similarly, the ideal-prefix telescope in Section~\ref{sec:conclude} avoids conditioning hash collision probabilities on words computed using the same hash.
\item \emph{Issuance modes and identical challenges.} Independent issuances and exact copies have distinct joint distributions (e.g., identical vs.\ independent serials); Section~\ref{sec:copies} constructs a distinct deterministic-issuance scheme rather than equating distributions of the base scheme. Moreover, \eqref{eq:common-challenge} relies on negligible plaintext guessing probability $2^{-\lambda}$ and yields no identical-challenge bit-distinguishing bound for growing $N$.
\end{enumerate}

\subsection{Asymptotic costs and concrete evaluation}\label{sec:costs}

The base scheme uses $h = 4\lambda$ hidden bits per record and an $8\lambda$-qubit mixed suffix; the pure-copy scheme adds a $\lambda$-qubit tag and a classical tree seed at setup. Although all dimensions are polynomial in $\lambda$, the exponents make the construction strictly an asymptotic feasibility result rather than a practical proposal. Evaluating the closed-form formulas of Sections~\ref{sec:tables} and~\ref{sec:scheme} at $\lambda = 128$ yields
\[
 L = 7, \quad K = 128, \quad H = 257, \quad J = 65{,}793, \quad f = 131{,}072, \quad B = 2{,}097{,}152,
\]
\[
 n_0 = 2^{82}, \quad n = 2^{210}, \quad n_p = 2^{10}, \quad m \approx 6.623 \times 10^{74}\text{ bits},
\]
with Clifford description length $k_U = 4(m + 8\lambda)^2 + 2(m + 8\lambda)$ bits prior to header encryption. At $\lambda = 128$, the asymptotic term $K \sqrt{K^{-L}} = 2^{L - L^2/2} = 2^{-17.5} \approx 5.39 \times 10^{-6}$ further underscores that the asymptotic security parameter $\lambda$ does not represent $128$-bit concrete security. Notice also that proof parameters such as $T_r = \lceil 2 K^2 \up(q) q / (\delta^2 \tau^2) \rceil$ and the small-range list size $r$ in~\eqref{eq:omega-bound} depend on the adversary and gap, and never appear in key generation or encryption.

\subsection{Comparison with closely related work}\label{sec:related-table}

Table~\ref{tab:literature} places our theorem alongside closely related single-decryptor encryption, unclonable encryption, key-leasing, and copy-protection results.

\begin{table}[ht]
\centering
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{1.65in}>{\raggedright\arraybackslash}X@{}}
\toprule
Work & Relevant result and distinction \\
\midrule
Kitagawa--Nishimaki \cite{KN23} (TCC~2023) & Single-key one-time strong secret-key SDE via succinct single-key CP-FE and conjugate-coded states. Our setting supports unbounded collusions and protects a full classical ABE record far longer than the secret word $x$. \\
\addlinespace[3pt]
Kitagawa--Nishimaki--Pappu \cite{KNP25} (CRYPTO~2025) & LWE-based PKE and selective ABE leasing support unbounded collusion with public-key and ciphertext sizes independent of issuance count. They require verified return of relevant keys; our game requires no deletion. \\
\addlinespace[3pt]
\c{C}akan et~al.\ \cite{CGKNY26} (CRYPTO~2026) & Table~\ref{tab:cakan-compare} separates their bounded LWE results from the iO results. Our setup is independent of the request count $q$. \\
\addlinespace[3pt]
Behera--\c{C}akan--Goyal \cite{BCG26} & Their public-key SDE uses coset states, post-quantum iO and post-quantum one-way functions. Theorem~23 covers correlated decision challenges, including identical batches for two sites. Our common challenge tests search, not decision. \\
\addlinespace[3pt]
Kitagawa et~al.\ \cite{KNSY26} (\texttt{arXiv:2609.08423v1}) & Robust SDE via copy-protected trapdoor functions (TDF-CP), instantiated from iO and LWE. Robustness against arbitrary malformed ciphertexts is an additional goal outside our theorem. \\
\addlinespace[3pt]
Peng--Wu \cite{PW27a,PW27b} (Jan.~2027) & Stateless public-key encryption for fresh batches and quantum copy-protection of multi-point or hidden-prefix functions with public-suffix puncturing are distinct from reusable secret-key decryption under~\eqref{eq:security-def}. \\
\addlinespace[3pt]
Coladangelo--Liu--Xie \cite{CLX26} (\texttt{arXiv:2608.17629v2}) & Simultaneous Goldreich--Levin reduction for BB84 unclonable encryption. Our Fourier step in Section~\ref{sec:fourier} is local and linear in mean operators before selecting two sites, importing no simultaneous-prediction theorem. \\
\bottomrule
\end{tabularx}
\caption{Comparison with closely related single-decryptor encryption, copy-protection, and unclonable-encryption constructions.}
\label{tab:literature}
\end{table}

\section{Identical Pure Keys with No Copy Bound}\label{sec:copies}

Fixing the coins of ordinary issuance would repeat the classical serial with every copy. For Corollary~\ref{cor:copies} we instead superpose issuance tapes indexed by tags. Rather than apply \cite[Theorem~5]{CGKNY26} as a black box, we adapt the purification framework of \cite[\S4]{CGKNY26}. Independent binary phases in the ideal experiment let us compare bounded moments using the Goldreich--Goldwasser--Micali tree~\cite{GGM86} and Zhandry's small-range method~\cite{Zha12}.

\subsection{A seeded LWE pseudorandom expansion}\label{sec:prg}

Set $n_p = \up(\max(1024, \lambda))$, $k_p = 64\log_2 n_p$, $m_p = 4 n_p$, and $b_p = \lceil\log_2(2 n_p^2 + 1)\rceil$. Partition a uniform seed of
\[
 s_p = n_p m_p k_p + n_p k_p + m_p b_p + 4 n_p
\]
bits into a uniform matrix $A_p \in \Z_{Q_p}^{n_p \times m_p}$ (with $Q_p = n_p^{64}$), a uniform secret $s \in \Z_{Q_p}^{n_p}$, and a tail of $m_p b_p + 4 n_p$ bits. Treat that tail as a uniform dyadic fraction in $[0,1)$ to sample the $m_p$ independent implemented discrete Gaussian errors $e_p$ of Section~\ref{sec:dist-est} by successively partitioning the current interval in proportion to the single-coordinate dyadic probabilities (exact half-open rational comparisons with polynomial bit length, enumerating only one coordinate at a time). Each of the at most $2^{m_p b_p}$ leaves has mass discrepancy at most one grid spacing, giving total variation distance at most $2^{-4 n_p}$ from the product implemented-error law. Output the first $s_p + 1$ bits of $(A_p, s^t A_p + e_p^t \bmod Q_p)$; this has strictly positive stretch because
\[
 (m_p - n_p) k_p - m_p b_p - 4 n_p \ge 1.
\]
For any efficient distinguisher against uniform, the distinguishing advantage is at most
\[
 \eta_p = \Delta_{n_p} + m_p 2^{-2 n_p} + 2^{-4 n_p},
\]
where $\Delta_{n_p}$ covers the circuit budget $C(r)$ specified in Section~\ref{sec:small-range} at this third padded dimension $n_p \in [\lambda, \poly(\lambda)]$. Iterating this one-bit stretch $b'$ times (retaining the first $s_p$ bits as the next seed and emitting the last bit, discarding the final seed) expands $s_p$ bits to $b'$ bits with distinguishing advantage at most $b' \eta_p$ by a standard hybrid over emitted blocks.

Let $r_0 = (n + n_0 + k_U + \lambda)^{20}$ be a padded random-tape length for one ordinary issuance (including its $8\lambda$-qubit suffix). Indeed, setting $P = n + n_0 + k_U + \lambda$, table generation uses fewer than $P^4$ stored bits and elementary digit draws (by $m$ and $W \le M_0$), polynomial coefficients use fewer than $P^4$ bits (by $D < J, h \le P, H J L K \le n$), there are $10 w \lambda$ preimage coordinates, $2 k_U$ header pairs, and at most $d$ basis steps, each using at most $P^5$ bits including rejection caps, while each Gaussian draw uses at most $4n + \lceil\log_2(2 n^{41} + 2)\rceil$ bits (and similarly at $n_0$). Thus ordinary issuance becomes a deterministic reversible preparation of a fixed pure state $|\phi(a)\rangle$ from tape $a \in \{0,1\}^{r_0}$ under a fixed master (compute classical data reversibly, copy the classical outputs, prepare suffix and record, apply the basis circuit, and uncompute workspace using $a$).

Using a fresh uniform root seed $z \in \{0,1\}^{s_p}$ kept solely in $\msk$, define a GGM tree function $F_z \colon \{0,1\}^\lambda \to \{0,1\}^{r_0 + 1}$ by expanding the current $s_p$-bit seed to $2 s_p$ bits at each of the $\lambda$ levels, following the branch indicated by the input bit, and expanding the leaf seed to $r_0 + 1$ bits. Write $F_z(t) = (a_t, b_t) \in \{0,1\}^{r_0} \times \{0,1\}$. Deterministic pure-state issuance prepares
\begin{equation}\label{eq:pure-key}
 |\Psi_z\rangle = 2^{-\lambda/2} \sum_{t \in \{0,1\}^\lambda} (-1)^{b_t} |t\rangle |\phi(a_t)\rangle
\end{equation}
by coherently computing and uncomputing $F_z$ around the controlled preparation of $|\phi(a_t)\rangle$. The $\lambda$-qubit tag register is part of the issued key; $z$ never enters $\ek$.

\subsection{A bounded-moment comparison with proof}\label{sec:small-range}

\begin{lemma}[Bounded-moment tree pseudorandomness]\label{lem:small-range}
Consider any efficient binary test applied to $q$ identical copies of $|\Psi_z\rangle$ together with arbitrary efficient context generated independently of $z$ (including the ordinary setup). Fix any power of two $r \ge r_* := \lceil 8 (m')^3 \rceil$ where $m' = 2\max(q, 1)$ (a proof parameter only). Replacing $F_z$ by a truly uniform random function $F \colon \{0,1\}^\lambda \to \{0,1\}^{r_0+1}$ changes the acceptance probability by at most
\begin{equation}\label{eq:omega-bound}
 \omega(q, r) = (\lambda + 1)\frac{16 (m')^3 r_*}{r} + r(2 s_p \lambda + r_0 + 1)\eta_p.
\end{equation}
\end{lemma}

\begin{proof}
The efficiency convention is essential: we invoke the lemma efficiently only for polynomially bounded $r$. For larger $r$ the numerical comparison requires a distinguishing bound at the actual circuit size, not an appeal to polynomial-time security.

Consider the tree hybrid at depth $i \in \{0, \dots, \lambda\}$ in which every length-$i$ prefix is assigned an independent uniform $s_p$-bit seed and descendants below depth $i$ are computed via the iterated stretch. Passing from depth $i$ to depth $i + 1$ compares assigning each length-$i$ prefix an expanded $2 s_p$-bit string (both children) versus a uniform $2 s_p$-bit string; at depth $\lambda$ we compare expanded versus uniform $(r_0 + 1)$-bit leaf outputs. Expanding the ket and bra of $|\Psi\rangle^{\otimes q}\langle \Psi|^{\otimes q}$ involves at most $2q\le m'$ distinct length-$i$ prefixes per term, and every descendant is a deterministic function of its prefix string and suffix. Hence, for any fixed postprocessing effect, the expected acceptance probability depends only on the joint distribution of the prefix strings on tuples of at most $m'$ prefixes.

For either prefix-string law, draw a list of $u$ independent strings and assign each prefix an independent uniform index in $[u]$. For $j \le m'$ distinct prefixes, a particular equality partition of their indices into $\ell$ classes has probability
\[
 \frac{(u)_\ell}{u^j} = x^{j-\ell}\prod_{a=0}^{\ell-1}(1-a x),\qquad x=1/u.
\]
Indeed, the $\ell$ classes need distinct indices. The ratio is polynomial in $x$, with value at zero equal to $1$ if $\ell=j$ and $0$ otherwise. Given any feasible partition, distinct classes receive independent strings, with a law independent of $u$. By linearity over ket--bra terms the acceptance probability is a polynomial $P(1/u)$ of degree at most $m'$, with $P(0)$ the independent-assignment probability. Thus $|P|\le1$ at zero and on the entire reciprocal grid, without implementing the grid experiments.

Let $M = \sup_{x \in [0, 1/r_*]} |P(x)|$. Rescaling $[0, 1/r_*]$ to $[-1, 1]$, any degree-$m'$ polynomial bounded by $M$ on $[-1, 1]$ expands in Chebyshev polynomials as $\sum_{k=0}^{m'} c_k \cos(k\arccos y)$ with $|c_k| \le 2 M$ (by orthogonality over $\theta \in [0, \pi]$ via product-to-sum identities). Since $|\frac{d}{dy}\cos(k\arccos y)| = |k\sin(k\theta)/\sin\theta| \le k^2$ (by induction using angle addition, and continuity at $\pm 1$), rescaling gives
\[
 \sup_{x \in [0, 1/r_*]} |P'(x)| \le 2 r_* \cdot 2 M \sum_{k=0}^{m'} k^2 \le 4 (m')^3 r_* M.
\]
The reciprocal grid $\{0\} \cup \{1/u : u \ge r_*\}$ has maximum gap at most $1/r_*^2$ on $[0, 1/r_*]$. At a point achieving $M$, comparing to the nearest grid point gives $M \le 1 + (4 (m')^3 r_* M)/(r_*^2) \le 1 + M/2$, whence $M \le 2$ and therefore $|P(1/r) - P(0)| \le 8 (m')^3 r_* / r$.

Only the point $u = r$ requires an implementation. We replace the uniform prefix-to-index map by a polynomial hash with all $m'$ coefficients independent and uniform. By interpolation, every set of size $\le m'$ among the prefixes at this depth has independent uniform hash values. This preserves the acceptance probability $P(1/r)$. We coherently evaluate a polynomial of degree at most $(m'-1)$ over $\F_{2^e}$, where $e = \max(1, \lambda, \log_2 r)$. The coefficient of the highest allowed power may be zero. We use an irreducible polynomial as in Section~\ref{sec:table-params} fixed as classical advice, or the uniform construction of Section~\ref{sec:uniform}. We zero-pad prefixes and truncate outputs to $\log_2 r$ bits.

Let $B'=\max(2s_p,r_0+1)$, let $C_0$ cover the test, context and $q$ preparations apart from list generation and access (including hashing and suffix computation), and let $C_1$ bound the cost of generating a list entry, including a single stretch hybrid. A reversible scan compares $\log_2 r$ address bits and conditionally copies at most $B'$ bits per entry, then clears its scratch. Including uncomputation, a sufficient circuit budget for $\Delta_{n_p}$ is
\[
 C(r)=C_0+r C_1+O\bigl(qr(B'+\log_2 r)\bigr).
\]
Only this chosen list is built. Switching its $r$ entries one by one costs at most $r b'\eta_p$ ($b'=2s_p$ internally and $b'=r_0+1$ at leaves). Applying the grid error $8(m')^3 r_*/r$ on both sides at each of the $\lambda + 1$ levels proves~\eqref{eq:omega-bound}, with zero oracle-security assumption on the classical generator.
\end{proof}

\subsection{Symmetrizing independent keys}\label{sec:symmetrize}

For the ideal uniform random function $F(t) = (a_t, b_t)$, averaging the $q$-copy density operator
\[
 \E_F\bigl[|\Psi_F\rangle^{\otimes q}\langle\Psi_F|^{\otimes q}\bigr]
\]
over the independent signs $(-1)^{b_t}$ annihilates every ket--bra tag pair $(t_1, \dots, t_q; t'_1, \dots, t'_q)$ unless every tag appears with even total multiplicity. Whenever $(t_1, \dots, t_q)$ consists of $q$ distinct tags, $(t'_1, \dots, t'_q)$ must therefore be a permutation of it, so there are no cross terms between distinct and repeated tag tuples. The repeated-tag block has trace at most $\binom{q}{2} 2^{-\lambda}$ by uniform diagonal weights. On the distinct-tag subspace, averaging over signs yields the exact mixture obtained by choosing $q$ distinct uniform tags $t_1, \dots, t_q$, drawing independent ordinary tapes $a_1, \dots, a_q$, and preparing the unit vector
\[
 \frac{1}{\sqrt{q!}} \sum_{\pi \in S_q} \bigotimes_{j=1}^q |t_{\pi(j)}\rangle |\phi(a_{\pi(j)})\rangle.
\]

An ordinary splitter receiving $q$ independent keys (without knowing their tapes) simulates this state as follows. Sample $q$ uniform tags (aborting on collisions, probability $\le \binom{q}{2} 2^{-\lambda}$). Prepare a uniform superposition over $\{0, \dots, q! - 1\}$ using $\lceil\log_2(q!)\rceil$-bit rejection capped at $\lambda$ attempts (abort probability $\le 2^{-\lambda}$; success yields exact uniform amplitudes). Convert the integer reversibly into factorial digits to permute the $q$ pairs $(|t_j\rangle, |\phi_j\rangle)$ controlled on the permutation register, and uncompute the permutation register by reading the ordered output tags against the known initial tag list (which is prepared in parallel with the received keys). Including both aborts (replacing any abort by a fixed legal fallback), the simulation error is at most $\chi_q = \bigl(1 + \binom{q}{2}\bigr) 2^{-\lambda}$ (trivial for $q \le 1$). By linearity, mixed inputs obtained by sampling tapes yield the exact averaged density matrix without needing relative phases between received states.

\subsection{Security, honest reuse, and identical-challenge search}\label{sec:copy-security}

A computational comparison cannot simply transfer the spectral projector in~\eqref{eq:security-def}: it need not be efficient. We transfer the alternating-projection test of Section~\ref{sec:filter} instead, with cutoffs $b + g/2$ and $b + g$. Each site runs $2\lambda + 1$ independent blocks of $\lceil 64/g^2 \rceil$ equality indicators, thresholding each block at midpoint $b + 3g/4$ and taking a majority across blocks. At distance $\ge g/4$ from the midpoint, each block errs with probability at most $1/16$ by its variance, so the majority errs with probability at most $\epsilon = 2^{-\lambda}$ on either side (as in Section~\ref{sec:table-correctness}). The resulting measurement effect is diagonal on the eigenbasis of $E_i$. Hence the all-pass probability is at least $p_g^{\mathrm{copy}} - N \epsilon$ in the pure-copy game and at most $p_{g/2}^{\mathrm{independent}} + \epsilon$ in the symmetrizing ordinary splitter's game (any joint eigenvector outside the all-$\ge (b+g/2)$ subspace has at least one low factor). Combining this efficient comparison with Lemma~\ref{lem:small-range} and Section~\ref{sec:symmetrize} yields
\begin{equation}\label{eq:copy-security}
 p_g^{\mathrm{copy}} \le p_{g/2}^{\mathrm{independent}} + (N + 1) 2^{-\lambda} + \chi_q + \omega(q, r),
\end{equation}
where $p_{g/2}^{\mathrm{independent}}$ is bounded by~\eqref{eq:main-security} (the ordinary setup in~\eqref{eq:copy-security} is the implemented one, so no ideal Gaussian or shuffle is needed inside the tree hybrids). For any putative inverse-polynomial lower bound on $p_g^{\mathrm{copy}}$, allow first for any count-branch loss (Section~\ref{sec:accounting}), then round the required polynomial list size up to a power of two $r$ so the grid term of~\eqref{eq:omega-bound} is below a quarter of the resulting bound. This fixes a polynomial $C(r)$ before invoking Decision-LWE; all remaining terms are negligible.

\paragraph{Honest reuse of pure keys.}
Decryption runs Section~\ref{sec:scheme} decryption coherently controlled on the classical components, copies the plaintext to a fresh output register, and uncomputes. For fixed setup, seed and honest ciphertext, the vector distance from ideal unchanged-key output is at most $\sqrt{2 e}$, where $e$ is the average over tags of the ordinary wrong-answer indicator (tag branches are orthogonal before reversal, and wrong answers are orthogonal to the right answer). Averaging also over honest setup and fresh encryption coins, $\E[e]$ for the ideal random function is the ordinary honest error; under $F_z$, it increases by at most $(2 s_p \lambda + r_0 + 1)\eta_p$ via a single-path hybrid on a uniform tag (the same bound covers unauthorized attributes). Telescoping $v$ honest uses against ideal prefixes gives expected vector distance at most $v\sqrt{2 \E[e]}$ (by Cauchy--Schwarz) and changes averaged event probabilities by at most $2 v \sqrt{2 \E[e]}$, proving polynomial honest reuse.

\paragraph{Identical-challenge search security.}
Let $J_c$ be the joint success effect when all $N$ sites are tested on a single common fresh ciphertext encrypting a uniform message $m' \in \{0,1\}^\lambda$, and let $J_* = \E[J_c]$. For every site $i \in [N]$, we have $0 \preceq J_* \preceq E_i \otimes I_{\neq i}$ because on every fixed challenge ciphertext all other tensor factors are contractions in $[0, I]$. Decompose a purification of the joint state into its all-good component (every site in $\ind_{[b+g, 1]}(E_i)$) plus $N$ mutually orthogonal components classified by the first site failing $b + g$. On the $i$-th failing component, $\|\sqrt{J_*}\, \psi_i\|^2 \le \langle \psi_i, (E_i \otimes I_{\neq i}) \psi_i \rangle \le (b + g)\|\psi_i\|^2$; on the all-good component, $\|\sqrt{J_*}\, \psi_0\| \le \|\psi_0\|$. With $b = 2^{-\lambda}$, the triangle inequality and Cauchy--Schwarz (including classical randomness) give
\begin{equation}\label{eq:common-challenge}
 \Pr[\text{all } N \text{ sites recover } m']
 \le \left(\sqrt{p_g} + \sqrt{N(2^{-\lambda} + g)}\right)^{\!2}.
\end{equation}
Because $g$ may be chosen as an arbitrarily small inverse polynomial, the common-challenge recovery probability is negligible under both~\eqref{eq:main-security} and~\eqref{eq:copy-security}. (As noted in Section~\ref{sec:boundaries}, setting $b = 1/2$ in~\eqref{eq:common-challenge} gives no nontrivial identical-challenge bit-distinguishing bound for growing $N$.)

\section{Uniform Version of the Assumption and Theorem}\label{sec:uniform}

The nonuniform formulation of Section~\ref{sec:conventions} simplifies taking maxima over comparison indices, but both schemes satisfy the matched theorem with \emph{uniform} quantum polynomial-time adversaries and uniform Decision-LWE (zero advice). Only two adjustments to the proof are needed; the constructions themselves are unchanged.

First, in Lemma~\ref{lem:small-range}, take the field extension degree to be the next power of two at or above $\max(1, \lambda, \log_2 r)$, constructed uniformly as a quadratic Artin--Schreier tower: starting from $\F_2$, in each current field $\F_{2^d}$ consider the $\F_2$-linear map $a \mapsto a^2 + a$. Its kernel is $\{0, 1\}$, so its image has codimension $1$; find a basis element $v$ outside the image by binary Gaussian elimination and extend by the irreducible quadratic $X^2 + X + v$. Repeating doubles the degree at each step with only logarithmically many doublings, so field arithmetic runs in uniform polynomial time and supplies the $m'$-wise independent hash of Lemma~\ref{lem:small-range} without advice.

Second, fix a uniform adversary, its polynomial runtime and sample bounds, and the polynomial gap, tolerance, and list-size formulas. The order matters: we maximize over comparisons only \emph{after averaging} over the honestly generated context. This avoids an exponential enumeration:
\begin{itemize}
\item In~\eqref{eq:e0}, index comparisons by $(T, S') \in \{0,1\}^{L-1} \times 2^{[L]}$ ($K^2/2$ pairs, no outer sum over $g$): draw both lists internally, output a constant on exact match, else insert $0$ into $T$ at the first differing group $g$ to form $S$ ($|S|=|T|$, so $(-1)^{|S|+|S'|}$ is $g$-independent) and toggle group~$g$'s first-list system ($K^2 d_1 \le 2 K^2 d_1$). In~\eqref{eq:e1}, process switched systems in group order and sample order, skipping duplicates. In~\eqref{eq:telescope}, sample $(r, c)$ internally and compute the adjacent instruction from the issued words; Cauchy--Schwarz bounds the norm by the root of the mean squared discrepancy without conditioning on individual parity masks.
\item In~\eqref{eq:abe-beta}, \eqref{eq:d1-d2}, and~\eqref{eq:beta-R}, sample the list, tables, setup, and test inputs via the simulators, outputting identical values on excluded branches. Assign every table vector key a fixed ordinal, skipping keys that must be exposed. Common-row descriptions and exponential-domain grid distributions are purely distributional proof steps; only the small-list hash is executed inside a decision distinguisher.
\item All remaining indices (counts, sites, pairs, issuance positions, coordinates, listed keys, subsets of $[L]$, tree depths, list entries, stretch steps, and a constant number of hybrid directions and term choices) are polynomially enumerable with constant nesting depth, and honest coins can be regenerated uniformly from scratch.
\end{itemize}

At each fixed power-of-two dimension $n'$, uniformly enumerate all $\lambda \le n'$ whose padded dimension equals $n'$ together with all applicable comparison indices; let $M$ be the next power of two at or above that count (padding with constant tests), and let $m_{\max}$ be the maximum sample count (ignoring unused columns). Both $M$ and $m_{\max}$ are polynomial and uniformly computable in $n'$. Let $d_i$ be the signed acceptance-probability difference of test $i$ on the true Decision-LWE distributions. Consider the single uniform distinguisher that chooses a uniform index $i \in [M]$, generates an independent auxiliary input using a fair coin to select either implemented-Gaussian LWE or uniform, runs test $i$ on the auxiliary input (outputting a fair bit if it returns $0$), and otherwise runs test $i$ independently on the given challenge input, complementing the output iff the auxiliary coin selected uniform. Expanding over the fair coin gives signed advantage
\[
 \frac{1}{2 M}\sum_{i=1}^M d_i \widetilde{d}_i
 \;\ge\; \frac{\max_i |d_i|^2}{2 M} - \frac{1}{2} m_{\max} 2^{-2 n'},
\]
where $\widetilde{d}_i$ uses the implemented Gaussian sampler in the auxiliary run (differing from $d_i$ by at most $m_{\max} 2^{-2 n'}$ by Section~\ref{sec:dist-est}, with $|d_i| \le 1$). Consequently, in the uniform proof one may substitute
\begin{equation}\label{eq:uniform-delta}
 \Delta_{n'} \le \sqrt{2 M\,\mathrm{Adv}_{\mathrm{uniform}}(n') + M m_{\max} 2^{-2 n'}},
\end{equation}
where $\mathrm{Adv}_{\mathrm{uniform}}(n')$ is the advantage of this single uniform distinguisher at fixed polynomial sample budget $m_{\max}$. Under uniform Decision-LWE, the right-hand side is negligible. Because any non-negligible success subsequence admits a fixed inverse-power lower bound, all tolerance and list-size formulas can be fixed for one uniform reduction, completing the uniform-QPT proof.

\section*{Finite verification}

The standalone script \texttt{verify.py} uses the Python standard library without external data, file writes, or network access. It uses integer and rational arithmetic, plus native complex arithmetic for small, exactly representable Pauli phases and traces. Run it with
\begin{verbatim}
OMP_NUM_THREADS=1 python3 -I -B -W error verify.py
\end{verbatim}
The $11$ suites are deterministic. Suite 1 checks selected inequalities on finite grids, including $n_0 = 2^{82}$, $n = 2^{210}$ and a record of $m \approx 6.62 \times 10^{74}$ bits at $\lambda = 128$. Suite 2 checks gadget preimage bases, kernel determinants, single-node evaluation and composite-modulus leftover-hash bounds with side information.

Suite 3 tests the recursion of Section~\ref{sec:abe-hiding}, $S = S_{v_l} + R_l Z$. On sampled multi-row instances it checks $B_P \equiv A S_P - P(v) G \pmod Q$ and $c_P \equiv c_A S_P \pmod Q$. At rejecting roots it checks every column of the negated-block kernel basis of Section~\ref{sec:preimages} and four sampled coset targets. It also checks $\|S\|_{\max} \le T w$.

Only the scalar AND-root regression exhausts its parameter choices: for the depth-$2$ program $v_1 \land v_2$ at $(1,1)$ with $R_1 = 0$, it enumerates every pair of a scalar and a binary row for each $Q \in \{8, 16, 32\}$. The two-row test samples matrices modulo 16 and checks all four inputs. The suite also runs $192$ multi-row depth-$3$ tree and DAG evaluations with seed $20270103$.

Suite 4 covers $\F_8$ arithmetic, policy polynomials, reversible evaluation, interpolation and two-sample masking. Suite 5 enumerates four-state two-step permutation paths and checks Fisher--Yates lifts, dithers and delayed openings. Suite 6 checks symplectic bases, Pauli overlaps, singular and noncommuting Schur-complement examples and decoy bounds.

Suites 7--9 follow the recovery argument: signed subset cancellation and collision tails, noncommuting operator paths, Fourier blocks and a Bell state, then filter laws, both reset outcomes and hash collisions. Suite 10 checks generator stretch, partition probabilities, binary phases, permutation symmetrization and grid rounding. Suite 11 checks quadratic field towers and the averaged comparison~\eqref{eq:uniform-delta}. These finite tests do not establish asymptotic security. At the example parameter in Suite 1 the script computes a 75-digit integer, the bit length of a record. It never constructs that record.

\subsection*{Lean~4 formalization}

The companion Lean~4.35.0 archive \texttt{UnboundedCollusionSecretKeySDE.tar.gz} formalizes finite probability, algebraic, and operator implications for all nine numbered environments in the manuscript (\texttt{main\_theorem} across $59$ modules, accompanied by finite non-vacuity checks in \texttt{non\_vacuity}). The development is explicitly partial (\texttt{status:~partial}) and conditional on explicit finite-model representation structures: it does not construct the concrete schemes or arbitrary efficient quantum strategies from the manuscript, and leaves scheme-to-model instantiation, uniform QPT complexity bounds, the plain Decision-LWE hardness assumption, polynomial honest reuse bounds, and the asymptotic limit external. All modules typecheck under standard Lean~4 axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) and are independently checked by stock \texttt{nanoda\_bin~0.4.33} across two clean-room builds; exact module inventories, scope boundaries, and replay commands are recorded in \texttt{SCOPE.md} and \texttt{verification.json} inside the archive.

\section*{Author contributions and use of AI}

Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean~4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean~4 formalization, verification scripting, and manuscript preparation.

\begingroup
\small
\raggedright

\endgroup


\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}

\bibitem{ARS26}
P.~Ananth, S.~Ragavan, and A.~Sahai,
\emph{Unconditional Unclonable Encryption},
arXiv:2607.21551v4 (2026).

\bibitem{BCG26}
A.~Behera, A.~\c{C}akan, and V.~Goyal,
\emph{Decisional Monogamy-of-Entanglement for Coset States and Applications to Unclonable Cryptography with Correlated Challenges},
arXiv:2608.18841v2 (2026).

\bibitem{BBC26}
A.~Bhattacharyya, A.~Broadbent, and E.~Culf,
\emph{Unconditional uncloneable encryption of arbitrary messages},
arXiv:2607.28561v2 (2026).

\bibitem{BGGHNSVV14}
D.~Boneh, C.~Gentry, S.~Gorbunov, S.~Halevi, V.~Nikolaenko, G.~Segev, V.~Vaikuntanathan, and D.~Vinayagamurthy,
\emph{Fully Key-Homomorphic Encryption, Arithmetic Circuit ABE and Compact Garbled Circuits},
Advances in Cryptology --- EUROCRYPT 2014, LNCS 8441, Springer, pp.~533--556 (2014).

\bibitem{CGKNY26}
A.~\c{C}akan, V.~Goyal, F.~Kitagawa, R.~Nishimaki, and T.~Yamakawa,
\emph{Multi-Copy Security in Quantum Cryptography and More},
Advances in Cryptology --- CRYPTO 2026, Part~V, LNCS 16804, Springer, pp.~30--61 (2026); arXiv:2510.12626v2.

\bibitem{CVWWW18}
Y.~Chen, V.~Vaikuntanathan, B.~Waters, H.~Wee, and D.~Wichs,
\emph{Traitor-Tracing from LWE Made Simple and Attribute-Based},
Theory of Cryptography --- TCC 2018, Part~II, LNCS 11240, Springer, pp.~341--369 (2018); Cryptology ePrint Archive, Paper 2018/897.

\bibitem{CLX26}
A.~Coladangelo, Q.~Liu, and Z.~Xie,
\emph{Unclonable encryption from BB84 states: a simultaneous Goldreich--Levin reduction},
arXiv:2608.17629v2 (2026).

\bibitem{GPV08}
C.~Gentry, C.~Peikert, and V.~Vaikuntanathan,
\emph{Trapdoors for Hard Lattices and New Cryptographic Constructions},
STOC 2008, ACM, pp.~197--206 (2008).

\bibitem{GGM86}
O.~Goldreich, S.~Goldwasser, and S.~Micali,
\emph{How to Construct Random Functions},
Journal of the ACM \textbf{33}(4), 792--807 (1986).

\bibitem{GVW13}
S.~Gorbunov, V.~Vaikuntanathan, and H.~Wee,
\emph{Attribute-Based Encryption for Circuits},
STOC 2013, ACM, pp.~545--554 (2013).

\bibitem{GV15}
S.~Gorbunov and D.~Vinayagamurthy,
\emph{Riding on Asymmetry: Efficient ABE for Branching Programs},
Advances in Cryptology --- ASIACRYPT 2015, Part~I, LNCS 9452, Springer, pp.~550--574 (2015); Cryptology ePrint Archive, Paper 2014/819.

\bibitem{GKW18}
R.~Goyal, V.~Koppula, and B.~Waters,
\emph{Collusion Resistant Traitor Tracing from Learning with Errors},
STOC 2018, ACM, pp.~660--670 (2018); Cryptology ePrint Archive, Paper 2018/346.

\bibitem{KW20}
S.~Kim and D.~J.~Wu,
\emph{Collusion Resistant Trace-and-Revoke for Arbitrary Identities from Standard Assumptions},
Advances in Cryptology --- ASIACRYPT 2020, Part~II, LNCS 12492, Springer, pp.~66--97 (2020).

\bibitem{KN23}
F.~Kitagawa and R.~Nishimaki,
\emph{One-out-of-Many Unclonable Cryptography: Definitions, Constructions, and More},
Theory of Cryptography --- TCC 2023, Part~IV, LNCS 14372, Springer, pp.~246--275 (2023); arXiv:2302.09836v1.

\bibitem{KNP25}
F.~Kitagawa, R.~Nishimaki, and N.~Pappu,
\emph{PKE and ABE with Collusion-Resistant Secure Key Leasing},
Advances in Cryptology --- CRYPTO 2025, Part~III, LNCS 16002, Springer, pp.~35--68 (2025); arXiv:2502.12491v2.

\bibitem{KNSY26}
F.~Kitagawa, R.~Nishimaki, Y.~Shirakawa, and T.~Yamakawa,
\emph{Trapdoor Functions with Secure Key Leasing and Copy Protection},
arXiv:2609.08423v1 (2026).

\bibitem{MW05}
C.~Marriott and J.~Watrous,
\emph{Quantum Arthur--Merlin Games},
Computational Complexity \textbf{14}(2), 122--152 (2005).

\bibitem{MP12}
D.~Micciancio and C.~Peikert,
\emph{Trapdoors for Lattices: Simpler, Tighter, Faster, Smaller},
Advances in Cryptology --- EUROCRYPT 2012, LNCS 7237, Springer, pp.~700--718 (2012).

\bibitem{PW27a}
Q.~Peng and P.~Wu,
\emph{Public-Key Unclonable Encryption from Plain LWE for Unbounded Polynomial Batches},
Hexagon Preprint 2701.00231v1 (January~1, 2027).

\bibitem{PW27b}
Q.~Peng and P.~Wu,
\emph{Plain-Model Quantum Copy-Protection without iO or the QROM for Multi-Point Functions and Hidden-Prefix GGM Pseudorandom Functions with Public-Suffix Puncturing},
Hexagon Preprint 2701.01543v1 (January~2, 2027).

\bibitem{Rag26}
S.~Ragavan,
\emph{Efficient Unclonable Encryption from Pauli Eigenstates},
arXiv:2607.21811v2 (2026).

\bibitem{Zha12}
M.~Zhandry,
\emph{How to Construct Quantum Random Functions},
FOCS 2012, IEEE, pp.~679--687 (2012).

\bibitem{Zha20}
M.~Zhandry,
\emph{Schr\"odinger's Pirate: How to Trace a Quantum Decoder},
Theory of Cryptography --- TCC 2020, Part~III, LNCS 12552, Springer, pp.~61--91 (2020).

\bibitem{Zha25}
M.~Zhandry,
\emph{Optimal Traitor Tracing from Pairings},
Advances in Cryptology --- EUROCRYPT 2025, Part~III, LNCS 15603, Springer, pp.~305--335 (2025); Cryptology ePrint Archive, Paper 2024/867.

\end{thebibliography}
\end{document}